\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=22mm,top=20mm,bottom=21mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{165267}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Ranks and the full BSD formula in radical fields},
pdfauthor={Yilin Liu},pdfkeywords={Birch and Swinnerton-Dyer conjecture, radical fields, ranks of elliptic curves, complex multiplication, Selmer groups, trace}}
\newcommand{\Q}{\mathbb Q}\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}\newcommand{\cP}{\mathcal P}
\newcommand{\X}{\mathrm{Sha}}\newcommand{\disc}{\operatorname{disc}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Gal}{\operatorname{Gal}}\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\one}{\mathbf 1}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\newtheorem{thm}{Theorem}\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}\newtheorem{prop}[thm]{Proposition}
\allowdisplaybreaks[1]
\title{Ranks and the full BSD formula in radical fields}
\author{Yilin Liu}
\date{26 December 2026}
\makeatletter
\def\@maketitle{\begin{center}\vspace*{-.65em}%
  {\LARGE\@title\par}\vskip .48em
  {\large\@author\par}\vskip .15em
  {\small\@date\par}\end{center}\vspace{-.55em}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
We determine the rank spectrum of the Fermat cubic in fields
generated by real cube roots and square roots when the rational
factors have rank at most one. Every value occurs with positive
discriminant density and full Birch--Swinnerton-Dyer over all
subfields of the normal closure. With one square root the spectrum
contains every integer below the degree. We also realize four
consecutive ranks over pure quartic fields. In an infinite cubic
radical tower we prove full BSD for pairs of curves whose ranks
sum to the field degree. We extend the rank identity to generalized
dihedral extensions with restricted ramification. We compute trace
quotients and give joint limit laws for three-primary
Tate--Shafarevich groups in unrestricted cubic layers.
\end{abstract}

\section{Statements}
Let $F_a$ be $x^3+y^3=az^3$ with its rational flex as origin, in Weierstrass form
$y^2=x^3-432a^2$. Put $F=F_1$, write $F_a^{(d)}$ for a quadratic twist,
and use positive rational radicals. Fix $h,g\ge1$. Write
$V=\F_3^h$, $D=\F_2^g$, $n=3^h$, $q=2^g$ and let $\cP$ be
the lines of $V$. Choose linear injections $x\mapsto a_x$
and $\beta\mapsto d_\beta$ from $V,D$ into the positive
rational cube and square classes respectively. Put $U=a(V)$ and
\[
 R_W=\Q(\sqrt[3]{a_x}:x\in W),\quad
 Q_J=\Q(\sqrt{d_\beta}:\beta\in J),\quad
 L=R_V Q_D,\quad K=L(\zeta_3)
\]
for $W\le V,J\le D$, writing also $R_U=R_V$.
Count unmarked fields once up to isomorphism, by
$|\disc L|\le X$ or $|\disc K|\le X$.
Full BSD includes equality of ranks, finiteness of $\X$
and the exact leading coefficient with all local factors.

\begin{thm}\label{T:interval}
For each $0\le j\le 2n-1$ the fields satisfying
\[
 \rk F(L)=qj/2,\qquad \rk F(K)=qj,\qquad
 \text{full BSD for }F/M\quad(\Q\subseteq M\subseteq K)
\]
have positive limiting density in both orders. For each $j$
one fixed $U$ already gives positive density in the whole family.
For $g=1$ this realizes every rank below $[L:\Q]$.
For $g\ge3$ the same conclusions hold for the additional ranks
$qj/4$ over $L$ and $qj/2$ over $K$, $n\le j\le3n-2$.
These lists are exhaustive when the rational factors in
\eqref{eq:weil} have rank at most one. For $g\ge2$ the rank
over $L$ is always even.
\end{thm}

\begin{thm}\label{T:profile}
Prescribe a linear function $\lambda_0:D\to\F_2$ and arbitrary
affine functions $\lambda_P:D\to\F_2$ for $P\in\cP$.
A fixed marked $U$ depending only on the constant terms gives
a positive-density family in each order with full BSD over
every subfield of $K$ and, simultaneously for all $W,J$,
\[
 \rk F(R_W Q_J)=\sum_{\beta\in J}
   \left(\lambda_0(\beta)+2\sum_{P\le W}\lambda_P(\beta)\right).
\]
Read bits as integers. Multiplying any square-root parameters by
$-3$ preserves ranks. Adjoining $\zeta_3$ doubles them.
\end{thm}

\paragraph{Complementary ranks.}
Put $D_a:y^2=x^3-a^2$. For every finite subfield $M$ of the
field generated by $\zeta_3$ and cube roots of $2,3$ and all primes
$7\bmod12$, Theorems~\ref{T:complement}--\ref{T:mixindex} give
\[
                \rk D_1(M)+\rk D_{17}(M)=[M:\Q].
\]
By Theorem~\ref{T:dihedral} this holds also in the anticyclotomic
tower of $\Q(\zeta_3)$, with ranks $(3^i\mp1)/2$ on the
degree-$3^i$ field fixed by conjugation. Theorem~\ref{T:traceall}
reduces trace to layers with elementary decomposition groups at
three. In unrestricted cubic layers the same rank identity holds
throughout the subfield lattice with limiting probability
$17/(17+3^h-1)$ by Corollary~\ref{C:randomcomp}.

\paragraph{Prescribed cubic layers.}
The main arithmetic assertion concerns only the fixed cubic layer.
Let $J=R_U$ or $R_U(\zeta_3)$ and $\kappa=2[J:\Q]/3$.

Let $T_{P,v}=\one_{v(P)\ne0}$, with columns indexed by representatives
$v$ of the lines of $V^*$. Choose the coordinate forms among the
representatives. Over $\F_2$ we have $TT^\top=I$, since the diagonal
counts $3^{h-1}$ and for $h\ge2$ the off-diagonal counts $2\cdot3^{h-2}$.
For $B:\cP\to\{0,1\}$ put
$m_B=2h+|\operatorname{supp}(T^\top B)|$.

\begin{thm}\label{T:cubic}
For any $B$ and every fixed $N\ge m_B$, there are
\[
 \gg_{h,N} X^{1/\kappa}\frac{(\log\log X)^{N-1}}{\log X}
\]
fields $J$ of absolute discriminant at most $X$ ramified at exactly $N$
primes away from $3$, admitting a marking with
\[
 \rk F_{a_x}(\Q)=B_{\langle x\rangle}\qquad(0\ne x\in V).
\]
All these curves have full BSD, as does $F$ over every subfield of
$R_U(\zeta_3)$. The bound gives positive lower density within the indicated
$N$-prime family. All classes of $U$ can be required to be cubes at $2$ and $3$.
\end{thm}

\begin{thm}\label{T:height}
For every $N\ge m_B$ and $\log H\ge C N^2$ with an absolute $C$,
each profile in Theorem~\ref{T:cubic} occurs on at least
\[
       H^N\,3^{-\binom{m-1}3+\binom{m-1-h}3}\exp\{-O(N\log(N\log H))\},
       \qquad m=N-((N-m_B)\bmod 2)
\]
distinct fields with all $N$ ramified primes away from three in
$[H,2H)$, exactly $m$ of them inert. In particular for any
$\varepsilon>0$ there are at least $H^{(1-\varepsilon)N}$ such
fields if $C$ is sufficiently large in terms of $\varepsilon$.
Without the common interval one can use $N=m_B$ and achieve
$\log|\disc R_U(\zeta_3)|\ll n h m_B^2$.
In particular there are fields of unbounded degree $n=3^h$ with
full BSD for $F$ on the entire lattice of the normal closure and
\[
 \rk F(R_U)=2n/3
    \gg \frac{\log|\disc R_U|}{(\log\log|\disc R_U|)^3}.
\]
\end{thm}

We use the cochain description of Koymans and Smith \cite{KS},
Smith's quadratic twist theorem \cite{S}, and the OpenAI theorems
on low Selmer corank, finiteness and Dedekind zeta zeros
\cite{Low,Fin,ERH}. Sections~\ref{sec:multiquad} and~\ref{sec:statistics}
use the weighted twist estimates of the companion paper \cite{Tw}.

Wu and Zhu \cite{WZ} prescribe an elementary $3$-primary
Tate--Shafarevich group on a rank-two Fermat cubic, and
Alderliefste \cite{Hex} prescribes both groups in marked isogenous pairs
of ranks one and two. Here the groups in ranks zero and one are
determined simultaneously for all nontrivial rational factors
attached to one Kummer space, subject to the incidence relations
among their prime supports.

\section{A family with an explicit isogeny Selmer group}
Use the $3$-isogenous model $C_a:y^2=x^3+16a^2$, whose quotient by the
rational point $(0,4a)$ is $F_a$. Write $\phi:C_a\to F_a$ and
$\widehat\phi$ for its dual. We use additive exponents for cube classes.
Take $h$ pairs of primes $p_i,q_i$ of residues $2,5\bmod9$,
both carrying the $i$th coordinate form. For each $v$ in the
support of $T^\top B$ take one additional prime of residue
$8\bmod9$ with color $v$. We may add further pairs of primes
$8\bmod9$, the two in each pair with the same arbitrary color.
Denote the resulting list of primes of residue eight by $r_j$,
with colors $v_j$. All primes are distinct and at least five.
The $m$ primes so far are inert in $\Q(\zeta_3)$. We can take
$m=N$ if $N-m_B$ is even and $m=N-1$ otherwise.

In the latter case include one split prime $s\equiv1\bmod9$
carrying the first coordinate. Require $p_1$ to be a noncube
modulo $s$, and every other inert prime to be a cube modulo $s$.
Use $s=1$ as a convention in the absence of a split prime.
In inert coordinates set
\[
       e(x)=\big((x_i,x_i)_{i=1}^h,(v_j(x))_j\big),\qquad
       a(f)=s^{[f_{p_1}]_3}\prod_{l\text{ inert}}l^{[f_l]_3},
       \qquad a_x=a(e(x)),
\]
with $[\ ]_3$ taking values $0,1,2$. This is an injective marking
and all $a_x$ are cubes at $2,3$. Write $I_x$ for the support of
$e(x)$ in the inert primes. Put
\[
 W_0=\{f\in\F_3^m:\textstyle\sum_i(f_{p_i}-f_{q_i})=0\},\qquad
 W_x=\{f\in W_0:\operatorname{supp}f\subseteq I_x\}\quad(x\ne0).
\]

\begin{lem}\label{L:kernel}
For $x\ne0$ the group $\Sel_\phi(C_{a_x})$ vanishes and
$\Sel_{\widehat\phi}(F_{a_x})$ consists of the Kummer classes
$[a(f)]$ with $f\in W_x$. Its quotient $H_x=W_x/\langle e(x)\rangle$
by the rational torsion line has dimension $|I_x|-2$.
\end{lem}

\begin{proof}
The dual descent is in $\Q^\times/\Q^{\times3}$ by the function
$y-4a_x$ on $C_{a_x}$. Its rational torsion image contains $[a_x]$,
by evaluating at $(0,-4a_x)$. At a prime dividing $a_x$ the local
image has dimension one by \cite[(4.5)]{KS} applied to the dual
isogeny. Hence it is generated by $[a_x]$, which has nonzero valuation
there. At an inert prime this exhausts the local space. At a split
prime $s$ dividing $a_x$, the local line is generated by the class
of $s p_1$. Comparison of valuations and unit classes forces the
exponent of $s$ to equal the exponent of $p_1$ modulo three.
If $s$ is present and does not divide $a_x$, both exponents
are zero by the support condition. Away from
$3a_x$ the image is unramified by good reduction, including at $2$,
where $C_1$ has the model $y^2+y=x^3$.

At $3$ reduce to $a=1$ by local scaling. A nontrivial class $t$ in
the local image would give $t^2z^3-ty^3=8$. If $3\nmid v_3(t)$
the two terms have distinct valuations, both nonzero modulo three,
which is impossible, including if one term vanishes. Nontrivial unit
classes generate the line of $2$, so it suffices to exclude $t=2$.
After division by $3^{3\min(v_3(z),v_3(y))}$ the left side is one
of $\pm2,\pm4,\pm6\bmod9$. The right side is either nonintegral,
zero modulo nine, or $8\bmod9$. Thus the local image is zero.
This gives precisely the stated inert equation. It is nonzero and
annihilates $e(x)$, since some coordinate pair is active.

The dual Selmer dimension is $|I_x|-1$. The Greenberg--Wiles
formula \cite[(4.6)--(4.7)]{KS} gives this same dimension for the
difference between the dual and forward groups. Indeed the global
invariant contribution is $-1$ and exactly the active inert primes
contribute $+1$ locally. Thus the forward group is zero, as claimed.
\end{proof}

Let $A_x$ be the Cassels--Tate form on $H_x$ from the exact sequence
$0\to C_a[\phi]\to C_a[3]\to F_a[\widehat\phi]\to0$, using the
identification of $\frac13\Z/\Z$ with $\F_3$. The rational torsion
line is in its radical before taking the quotient. The usual exactness
of this pairing \cite[(1.4), (6.7)]{KS} gives
\begin{equation}\label{eq:rank}
 \dim\Sel_3(C_{a_x})-1=\dim\ker A_x .
\end{equation}
There is exactly one rational $3$-torsion dimension by the Weil
pairing. Finiteness of $\X$ over $\Q$ \cite{Fin} and its alternating
pairing show that the right side has the same parity as the rank and
bounds it above. If $A_x$ is of maximal rank then the $3^\infty$-Selmer
corank equals $|I_x|\bmod2$, and \cite{Low} gives full BSD.

By construction $|I_x|\equiv B_{\langle x\rangle}\pmod2$. It remains
to make the forms of maximal rank simultaneously, including each
pair $x,-x$.

\section{A trilinear form and its diagonal}
\begin{lem}\label{L:inert}
There is a trilinear $T_0:W_0^3\to\F_3$, alternating in its last
two entries, such that
\begin{align}
 A_x(f,g)&=T_0(e(x),f,g)\qquad (f,g\in W_x),\label{eq:restriction}\\
 T_0(e,e,g)&=c\sum_{i=1}^h
           (e_{p_i}^2 g_{p_i}-e_{q_i}^2 g_{q_i})
                   \qquad(e,g\in W_0)\label{eq:bock}
\end{align}
for a common $c\in\F_3^\times$.
\end{lem}

\begin{proof}
Use additive cochains, writing $M=\mu_3$ in coordinates with
Galois action $\omega=\pm1$. Identify $M^{\otimes2}$ with
$\F_3$ and $M^{\otimes3}$ with $M$. Let $S$ consist of
$2,3,\infty$, the $m$ inert primes and $s$ if present. Use
the Kummer cocycles $Z_f$ of $a(f)$, chosen linearly by fixing
cube roots of the primes. Choose local embeddings so that
$Z_f$ is zero as a cocycle at $2,3,\infty$ for every $f\in W_0$.
At each inert $l$ arrange that $Z_f=f_l\xi_l$ locally, where
$\xi_l$ is the Kummer cocycle of $l$. Indeed the cube roots of
all other primes at $l$ can be taken in $\Q_l$. At $s$ all
classes already have the form $f_{p_1}\xi_s$ with $\xi_s$
the cocycle of $s p_1$, since the other inert primes are local
cubes and the action on $M$ is trivial. At $3$ the cube roots
of the products associated to a basis of $W_0$ can all be taken
in $\Q_3$, by the unit equation defining $W_0$.
In each case the prescribed choices are realized by a global
embedding into the local algebraic closure since the prime
classes are independent over $\Q(\zeta_3)$.

Choose trilinearly a $2$-cochain $P(e,f,g)$ on $G_{\Q,S}$ with
values in $M$ satisfying
$dP(e,f,g)=Z_e\cup Z_f\cup Z_g$.
This is possible by $3$-cohomological dimension at most two,
choosing primitives on basis triples. The difference
$P(e,f,g)-P(e,g,f)$ is locally a cocycle everywhere in $S$
because of the proportionality just arranged. Define
\[
 T_0(e,f,g)=\lambda\sum_{l\in S}\operatorname{inv}_l
             \big(P(e,f,g)-P(e,g,f)\big)
\]
with the invariant in $\frac13\Z/\Z$ identified with $\F_3$.
A change of global primitive does not change the sum by reciprocity.

Here is the normalization giving \eqref{eq:restriction}.
The extension $0\to\F_3\to C_a[3]\to M\to0$ is split for $a=1$
and has extension cocycle equal to a fixed nonzero multiple of
$Z_e$ for $a=a(e)$. Indeed the twisting class in
\cite[(4.1)--(4.4)]{KS} with $d=1$, parameter $4a$, is $a^2$.
Use the indicated linear section $\sigma_0$ of the quotient. Then
$d(\sigma_0 Z_f)$ paired with $Z_g$ gives a fixed nonzero multiple of
$Z_e\cup Z_f\cup Z_g$ by the Weil pairing. In the cochain
definition of the Cassels--Tate form
\cite[proof of Proposition 4.1]{KS}, choose local Selmer lifts
$\Phi_{f,l}$ projecting to the actual cocycles $Z_f|_l$.
At every active $l$ use $f_l$ times a single lift of $\xi_l$,
possible by the local condition and the local Kummer sequences.
For $s$ use the label $f_{p_1}$ in this rule.
Use zero at inactive places and at $2,3,\infty$. The correction
$(\sigma_0 Z_f-\Phi_{f,l})\cup Z_g$ is symmetric in $f,g$ since it is
proportional to $f_l g_l$. Subtracting the formula with $f,g$
interchanged removes these terms and doubles the alternating
pairing. This yields \eqref{eq:restriction} for a fixed
$\lambda\ne0$, independent of the exponent vector. The definition
of $T_0$ itself made no support restriction.

Set $X=Z_e,Y=Z_g$ and denote pointwise multiplication by a dot.
Since $d(X\cdot Y)=-X\cup Y-Y\cup X$, we can use
$2(X\cdot X)\cup Y-X\cup(X\cdot Y)$ as primitive of
$X\cup X\cup Y-X\cup Y\cup X$. Locally this is $e_l^2 g_l$
times the connecting cocycle for $\xi_l$ under
$(\Z/9)(\widetilde\omega)\to M$, with the same signs modulo nine.
Indeed lifting $a,b\in\F_3$ to $0,\pm1$ gives
$(\hat a+\hat b-\widehat{a+b})/3=-a^2 b-ab^2\bmod3$
by cubing modulo nine. Take $a=\xi_l(\sigma)$ and
$b=\omega(\sigma)\xi_l(\tau)$.

This connecting class vanishes exactly when
$l\equiv\omega(l)\bmod9$. A lift must send tame inertia to
a unit, and Frobenius conjugates inertia to its $l$th power.
Conversely the congruence lets us lift both generators in the
tame presentation. Local invariants detect the obstruction.
Thus the coefficients at $s$ and the $r_j$ vanish and those at $p_i,q_i$ are nonzero. Finally
$T_0(e,e,e)=0$. Apply this with $e$ supported on any $p_i,q_j$,
both entries equal to one. It forces the coefficients at all
$p_i$ to be one common $c$ and those at all $q_j$ to be $-c$.
This proves \eqref{eq:bock}.
\end{proof}

\paragraph{A single target on $W_0$.}
Write $s_i=(f_{p_i}+f_{q_i})/2$, $d_i=f_{p_i}-f_{q_i}$,
$D_i=\sum_{l<i}d_l$, $z_j=f_{r_j}$ as linear forms in $f$.
Order the extra primes arbitrarily. Take
\[
 T_*=c\sum_i\big[s_i\otimes(s_i\wedge d_i)
       +(d_i-D_i)\otimes(D_i\wedge d_i)\big]
      +\sum_{j<k}(v_j\circ\mathbf s)\wedge z_j\wedge z_k .
\]
Its diagonal is \eqref{eq:bock}. Indeed
$a^2a'+b^2b'-(a+b)^2(a'+b')=(b-a)(ab'-ba')$
in characteristic three. Applied to $D_i,d_i$ the left side
telescopes to $\sum d_i^2d_i'$ since $\sum d_i=0$. Adding
$\sum s_i(s_i d_i'-d_i s_i')$ gives the required difference
of the $p_i,q_i$ terms. Here primes denote evaluation at the
second argument. For $e=e(x)$ only the first and last wedges
survive contraction, since $d_i(e)=0$ and $s_i(e)=x_i$.

To verify maximal rank, put $I=\{i:x_i\ne0\}$ and fix one
$s_i$ for $i\in I$ to be zero to take the quotient by $e$.
The coordinates $d_i$ for $i\in I$ have the single relation
$\sum d_i=0$. The first term of $T_*$ pairs the remaining
$s_i$ perfectly with the $d_i$. The second term has no $d_i$.
After eliminating this nonsingular block, the form on the
active extra primes has upper entries $v_j(x)$ in positions
$j<k$. No correction is introduced, since these coordinates
pair only with the $s$ side of the first block. An alternating
matrix of even size with upper entries $a_i$ in every position
$i<j$ has Pfaffian $a_1a_3\cdots a_{2l-1}$. This follows by
replacing the last basis vector by its difference with the
preceding one and expanding along that vector. The active
coefficients are nonzero, so every even leading block is
nonsingular. This proves maximal rank for both parities.

\section{Prescribing the alternating part}\label{sec:count}
Order the $m$ inert primes from $0$ to $m-1$ with $p_1$ first.
Write $l_j$ for the prime in slot $j$, $u_j$ for its local unit
class at three in coordinates generated by $2$, and $b_j$ for the
$j$th coordinate vector.
Thus $u_0=1$ and $w_j=b_j-u_j b_0$ for $j>0$ is a basis of
$W_0$. We hold $l_0$ and $s$ fixed while choosing the remaining primes.
Consequently $c$ in \eqref{eq:bock} is fixed, since it is determined
by the local connecting class at $l_0$. By polarization $T_0-T_*$
is alternating on $W_0$ for every list. We only need to prescribe the coordinates
$T_0(w_k,w_i,w_j)$ with $0<i<j<k$.

\paragraph{One prime at a time.}
Make the cochain choices of Lemma~\ref{L:inert} once for the
union of the finite candidate sets, with the same unit equation
and the same label at $s$ as at $l_0$. Extend tuples by zeros.
At unused primes all local cocycles and lifts for that tuple
are zero. The construction and reciprocity therefore give one
$T_0$ whose restriction works on every tuple. In particular
a coordinate on three old slots stays fixed.

Suppose $d$ slots besides $l_0$ have been filled.
For $1\le i<j\le d$ put $Z_i=Z_{w_i}$ and take
\[
             dc_{ij}=Z_i\cup Z_j,\qquad
             c_{ij}:G_\Q\longrightarrow\F_3 .
\]
The cup vanishes in cohomology locally by proportionality and
graded commutativity at the indicated places and by
unramifiedness elsewhere. Hence it vanishes globally by the
Brauer local-global theorem over $\Q(\zeta_3)$ and restriction
of degree two. Take $c_{ij}$ unramified off $2,3,s,l_0,\ldots,l_d$.
Indeed any extra inertia maps to the central $\F_3$ in the
group below. A nonzero map requires a prime $p\equiv1\bmod3$
and can be removed by subtracting a cubic character modulo $p$.
Only finitely many corrections are needed by continuity.

Write $w(l)$ for the next basis vector at a candidate $l$.
Compared with any reference candidate $l'$ we have
\begin{align}
 &T_0(w(l)-w(l'),w_i,w_j)\notag\\
 &\hspace{12mm}=\gamma\big(C_{ij}(\operatorname{Frob}_l)
                -C_{ij}(\operatorname{Frob}_{l'})\big),\quad
 C_{ij}(g)=c_{ij}(g^2)/2\quad(\omega(g)=-1),
 \label{eq:oneprime}
\end{align}
with one fixed $\gamma\in\F_3^\times$.
Indeed $Z=Z_{w(l)-w(l')}$ is the cocycle of $l/l'$.
In the two orders use primitives $-Z\cup c_{ij}$ and
$-Z\cup c_{ji}$, where $c_{ji}=-c_{ij}-Z_i\cdot Z_j$.
Changing a primitive adds a global cocycle, with zero sum
of invariants. At the old primes, at $s$ and at all other
places in our set except $l,l'$, $Z$ is zero. At $l,l'$ both
$Z_i,Z_j$ are zero, so the difference is $-2 Z\cup c_{ij}$.
The invariant of a Kummer class cupped with an unramified
character is the valuation times its Frobenius value up to the
fixed reciprocity sign. Here $c_{ij}$ is locally a character,
giving \eqref{eq:oneprime}.

The maps $(\omega,(Z_i),(c_{ij}))$ form a homomorphism with product
\[
 (u,x,a)(v,y,b)=(uv,x+uy,a+b-(x_iuy_j)_{i<j}).
\]
An element with $u=-1$ squares into the center, so the $C_{ij}$
are class functions on this coset. Include also the abelian
coordinates modulo nine and in the cubic quotient modulo $s$
if present. A tame inertia element at $l_i$ can have
$x$ the $i$th unit vector and $u=1$. Its commutator with
the analogous element at $l_j$ is central with coordinate
$-1$ at $ij$ and zero elsewhere. Multiplying by it translates
$C_{ij}$ by $-1$, since the square doubles the translation.
This preserves the abelian coordinates. Thus all $\binom d2$
new entries are jointly uniform for the group measure
conditional on the residue tests, even for fixed old primes.

For clarity let all primes be at most $2H_+$, and choose the
new prime in $[H,2H)$. For any prescribed new entries the count is
\begin{equation}\label{eq:onecount}
 \rho\,3^{-\binom d2}\int_H^{2H}\frac{dx}{\log x}\,
 \left(1+O\big(e^{C m^2}\log^3(2H_+)H^{-1/2}\big)\right),
 \qquad \rho=\begin{cases}1/6&s=1,\\1/18&s>1.\end{cases}
\end{equation}
Indeed the two abelian tests are independent by the Chinese
remainder theorem. The degree $D$ of the Galois extension is at most
$18\cdot3^{d+\binom d2}$ and its log discriminant is at most
$D\log(6s l_0\cdots l_d D)$ by the usual different bound.
Apply effective Chebotarev \cite{LO,ERH} to the indicated
union of classes. Factors polynomial in $D$ and the reciprocal
density, as well as the exclusion of already used primes,
are absorbed in the displayed error. In particular we need
no uniformity theorem for the much larger field defined by
all candidates.

\paragraph{Leaving a complement free.}
Order the slots so that the $h$ primes $q_i$ come last.
The earlier $w_j$ span a complement $C$ to $e(V)$ in $W_0$,
since projection to the $q_i$-coordinates is an isomorphism
on $e(V)$. Choose all these earlier primes freely subject to
the residue tests. Let $\Delta$ be the pullback of
$(T_0-T_*)|_{C^3}$ under projection along $e(V)$. It is now
fixed. Prescribe $T_0=T_*+\Delta$ on the remaining coordinates
by \eqref{eq:oneprime}--\eqref{eq:onecount}. This suffices
by alternation, and leaves every contraction by $e(x)$ unchanged.
Thus only
$\binom{m-1}3-\binom{m-1-h}3$
scalar tests are needed. More generally any prescribed alternating
part on all slots is available by starting at the first slot,
with one independent factor $1/3$ per entry up to the relative
errors in \eqref{eq:onecount}.

\begin{cor}\label{C:sha}
On the constructed families attaining the target, for every
$0\ne x\in P$ and $a=a_x$ one has
\[
 \X(C_a/\Q)[3^\infty]=0,\qquad
 \X(F_a/\Q)[3^\infty]\simeq
                  (\Z/3)^{|I_x|-2-B_P}.
\]
In particular each extra pair of primes of the same color $v$
increases this dimension by two precisely on the lines where
$v$ does not vanish, preserving all prescribed ranks.
\end{cor}
\begin{proof}
Maximal rank of $A_x$ gives $\dim\Sel_3(C_a)-1=B_P=\rk C_a(\Q)$,
so $\X(C_a/\Q)[3]=0$. The entire $3$-primary group of $F_a$ is
therefore killed by $\widehat\phi$, hence by three. Moreover
$\Sel_\phi(C_a)=0$ gives $F_a(\Q)=\phi C_a(\Q)$, so
$\widehat\phi F_a(\Q)=3C_a(\Q)$. Removing the Kummer subspace
of dimension $B_P+1$ from the dual Selmer dimension $|I_x|-1$
gives the claim.
\end{proof}

\paragraph{Field counts.}
By Kummer theory the normal closure group is
$U^\vee\rtimes\langle c\rangle$ with complex conjugation $c$
acting by inversion. Indeed positive rational cube classes inject
over $\Q(\zeta_3)$ by the norm. Thus the normal closure recovers $U$,
and the multiplicity from markings, slot permutations and choices of
primes above split primes is bounded for fixed $h,N$.
At a ramified prime outside $3$ inertia has order three and acts
freely on the embeddings of either field, contributing exponent
$\kappa$. The contribution at $3$ is bounded for fixed $h$ by
finiteness of the local cube-class group. The same observations
give the upper bound $O_{h,N}(X^{1/\kappa}(\log\log X)^{N-1}/\log X)$
in the entire $N$-prime family by Landau's fixed-$N$ estimate.

When present choose $s$ first in its progression. Next choose
$l_0$, prescribing either nontrivial cubic character value
modulo $s$ if present. These choices and each further inert
prime without tensor tests have positive prime density by the
same estimate as \eqref{eq:onecount} with no cochains.
The choice of $l_0$ fixes the diagonal constant before any
tensor tests.

For fixed $N$ set $Y=c_h X^{1/\kappa}$ with $c_h$ small.
Use disjoint dyadic boxes for the first $N-1$ primes between
$\exp(\sqrt{\log Y})$ and $Y^{1/(3N)}$, and a final dyadic
interval just below $Y$ divided by the product of their upper
endpoints. Each box retains a positive proportion since
$\log H\gg\sqrt{\log Y}$ and $H_+\le Y$ in \eqref{eq:onecount}. The sum of reciprocal primes in the first
range is $\asymp\log\log Y$ per progression. Thus summing gives
$\gg_{h,N}Y(\log\log Y)^{N-1}/\log Y$, as claimed.
The ranks follow by \eqref{eq:rank} and the subfield assertion
by the decompositions below.

\paragraph{Height.}
For Theorem~\ref{T:height} take every prime in $[H,2H)$.
Each relative error in \eqref{eq:onecount} is below $1/2$
for $\log H\ge C N^2$ with sufficiently large absolute $C$.
Multiplying the counts gives at least
$(cH/\log H)^N 3^{-\binom{m-1}3+\binom{m-1-h}3}$ tuples.
Each field recovers its ramified set, costing at most $N!$
orders. This proves both counts.
For the discriminant bound take $N=m_B$, so $s=1$.
Take $l_0=11$, and all other primes before the $q_i$ from
the first available primes in their respective progressions.
They are $O(m_B\log(2m_B))$ by the prime number theorem in
fixed progressions. Only the $h$ primes $q_i$ need
$\log H=Cm_B^2$. Each tame prime contributes exponent $4n/3$
in the normal closure, and three contributes $O(n)$ since
the local classes are cubes. This gives the stated bound.
Finally take just one extra slot with $v(x)=x_1$. The rational
factors of rank one correspond exactly to the $2\cdot3^{h-1}$
vectors with $x_1\ne0$. We have $m_B=2h+1$ and
$\log|\disc R_U|\gg n$ by tame ramification. This proves
Theorem~\ref{T:height}.

\section{Quadratic layers and discriminant density}
For a finite space $D_0$ of positive rational square classes put
$Q(D_0)=\Q(\sqrt d:d\in D_0)$. For $W\le V$ write
$M=R_W Q(D_0)$. Then
\begin{equation}\label{eq:weil}
 \Res_{M/\Q}F\ \sim_{\Q}\ \prod_{x\in W,\ d\in D_0}F_{a_x}^{(d)} .
\end{equation}
Indeed for $s=\sqrt[3]{a_x}$ the map from $F_{a_x}$ to $F$ in
Weierstrass coordinates divides $x,y$ by $s^2,s^3$. After adjunction,
the resulting product map on tangent spaces is the character
table of $W^\vee$ up to column scalars. This proves the cubic isogeny.
For the quadratic factors use the usual character decomposition,
or the analogous square-root maps. Replacing $d$ by $-3d$ leaves
the rational isogeny class unchanged by the rational $3$-isogeny.
Adjoining $\zeta_3$ doubles each factor.

These decompositions also cover all subfields, with signed quadratic
classes allowed. Indeed the full group is
$(U^\vee\rtimes\langle c\rangle)\times D_0^\vee$. This follows from
Kummer theory since positive square classes inject over $\Q(\zeta_3)$
and the remaining degrees are coprime. A subgroup meeting $U^\vee$
in $H$ has, modulo $H$, a projection injective into the elementary
abelian $2$-group. Any lift with trivial $c$ coordinate has zero
cubic coordinate modulo $H$ since it has order at most two. A
lift of a reflection can be conjugated by a translation to have
zero cubic coordinate. This gives precisely the asserted description
up to conjugation. The group recovers $U$ and the positive square
classes from the corresponding Kummer extensions over $\Q(\zeta_3)$.
For $h\ge1$ the normal field is the normal closure of the real
radical field since the core of $\langle c\rangle$ is trivial.
Isogeny and restriction of scalars transfer ranks, $L$-functions
and full BSD by \cite[Theorem 1]{Mi} and
\cite[Theorem I.7.3 and Remark I.7.5]{AD}.

The curve $F$ has rank zero, for example by Fermat's theorem
for exponent three. Finiteness \cite{Fin} and \cite{Low} give
full BSD. This proves the last assertion of Theorem~\ref{T:cubic}.

\paragraph{Prescribing the new ranks.}
Choose $U$ by the construction above, including a pair of
extra primes of residue eight at every dual direction not yet
represented. This leaves $B$ unchanged and makes every direction
available for the quadratic signs.
For squarefree $d>0$ put $d'=d/3^{v_3(d)}$. Then
\begin{equation}\label{eq:fermat}
                 w(F^{(d)})=\leg{d'}3 .
\end{equation}
Indeed $F$ has conductor $27$ and sign $+1$. Apply the coprime
quadratic twist formula with $d$ if $3\nmid d$ or with $-d'$
otherwise, using the $3$-isogeny in the second case. For the
constructed $a_x$, all primes dividing $a_x$ are at least $5$
and the classes at $2,3$ are cubes. For $x\in P\setminus\{0\}$
we get
\begin{equation}\label{eq:aff}
 w(F_{a_x}^{(d)})=w(F^{(d)})\,(-1)^{B_P+(Tz(d))_P},\qquad
 z_v(d)=\sum_{l\text{ inert of color }v}v_l(d)\pmod2.
\end{equation}
At $p\ge5$ the signs of $y^2=x^3+c$ at valuations $0$, $2,4$ and
$1,3,5$ modulo six are respectively $1$, $(-3/p)$ and $(-1/p)$
\cite[Proposition 3.1]{Des}. Thus the ratio changes by $-1$
exactly at active inert primes dividing $d$. The other places
give the same ratio as at $d=1$.

Take $B_P=\lambda_P(0)$. Both $(d'/3)$ and $z(d)$
are homomorphisms on positive square classes. At each basis
vector prescribe the unit character at three for $\lambda_0$
and take $z(d)=T^\top(\lambda_P-\lambda_P(0)-\lambda_0)_P$
on that vector. One inert prime per color suffices.

\section{Quadratic characters in discriminant order}\label{sec:multiquad}
The count rests on a weighted quadratic estimate. A typical
nonzero character here uses a proportion $q/(2(q-1))$
of the varying primes.

\begin{thm}\label{T:affine}
Fix $U$, possibly zero, and finitely many elliptic curves $A/\Q$
each with $j=1728$ or with a rational isogeny to a curve
admitting no rational cyclic four-isogeny. This includes all
curves with $j=0$.
In either order all $A^{(d_\beta)}$ with $\beta\ne0$ have
full BSD and rank $(1-w)/2$ over $\Q$ outside a proportion
$(\log\log X)^{-1/4+o(1)}$, also with fixed attainable local
square classes on the generators. In particular if the base
curves have full BSD over $\Q$, they have full BSD over every
subfield of $Q_D$ with density one.
\end{thm}

\begin{proof}
Mark the square classes uniformly. Put $b=\prod p$ over
$p\ge5$ with nonzero cubic valuation row, and take a fixed
set $S$ of primes including $2,3$, the primes of $b$ and
the bad primes. For $J=L,K$ put $m_J=[J:\Q]/2$,
$Y=X^{1/m_J}$. Write $u$ for the squarefree support of the
quadratic rows off $S$. With fixed local maps at $S$,
\[
           |\disc J|^{1/m_J}=C_J u,\qquad C_J\gg b^{4/3}.
\]
Indeed at $p\ge5$ inertia has order $3,6,2$ on the cubic-only,
shared and quadratic-only supports and acts freely on
embeddings. The two other local factors take finitely many
values for fixed degrees.

Off $S$ take $u\le T=Y/C_J$ with weight $z^{\omega(u)}$,
$z=q-1$, and independent uniform nonzero quadratic rows.
This counts the markings before imposing spanning and the
unit data at $S$. Both tests together cost a bounded factor.
Indeed in the intervals of \cite[Section 3]{Tw}, the rows
span with probability tending to one. Given spanning on the
large slots, the independent uniform unit classes there give
uniform unit maps by the Chinese remainder theorem.
Thus by Selberg--Delange the marked count for each local map
is asymptotic to
\begin{equation}\label{eq:kernelmass}
 \frac{Y(\log Y)^{z-1}}{C_J\Gamma(z)|A_S|^g}
 \prod_p\big[(1-1/p)^z(1+\one_{p\notin S}z/p)\big],\qquad
 A_S=\prod_{p\in S}\Z_p^\times/\Z_p^{\times2}.
\end{equation}

For $\beta\ne0$ write $u=ac$ according as a row acts
nontrivially or trivially on $\beta$. The weights are
$m^{\omega(a)}(z-m)^{\omega(c)}$ with $m=q/2$.
The class $d_\beta$ is $a$ times a fixed factor.
Apply \cite[Theorems 3 and 23]{Tw} to $a\le T/c$,
using exponent two for $j=1728$. Dropping coprimality in
the exceptional count costs a bounded factor since
\[
 \sum_{c\le T}\frac{\mu^2(c)(z-m)^{\omega(c)}}c
              \ll(1+\log T)^{z-m}.
\]
For $T/c\ge\exp\sqrt{\log T}$ the claimed rate is uniform.
In the remaining range summing first over $c\le T/a$ and
then over $a<\exp\sqrt{\log T}$ costs $O((\log T)^{-m/2})$
in relative mass, with this range empty if $m=z$.
Finish by a finite union and quadratic character decomposition.
\end{proof}

\paragraph{Affine profiles.}
For fixed $U$ apply Theorem~\ref{T:affine} to all $F_{a_x}$.
The local choices above therefore give
$\rk F^{(d_\beta)}(\Q)=\lambda_0(\beta)$ and
$\rk F_{a_x}^{(d_\beta)}(\Q)=\lambda_P(\beta)$ for $0\ne x\in P$,
with full BSD. Apply \eqref{eq:weil}. At the top $\lambda_0$
contributes $0$ or $q/2$ and each line contributes $0,q$ or
$2q$. This proves Theorem~\ref{T:profile} and gives all multiples
of $q/2$ in Theorem~\ref{T:interval}. The remaining ranks follow
from Theorem~\ref{T:allsigns} below.

For fixed $U$ the new signs depend on finite local data by
\eqref{eq:allsigns} below. By \eqref{eq:weil}, full BSD on the
entire lattice then reduces, up to density zero, to the lattice
of $R_U(\zeta_3)$. This gives limiting densities at fixed $U$,
also after taking finite unions over markings. To sum over $U$, now take $S$ to consist of
$2,3$ and the primes of $b$ and ignore the unit tests.
The normalized contribution with $b>Z$ is
\[
  \ll_{h,g} \sum_{b>Z}\frac{(q(n-1))^{\omega(b)}}{b^{4/3}}
                        =o_{Z\to\infty}(1)
\]
by counting valuation rows and using the support bound.
This gives positive limiting densities in the full family.

One can also prescribe the linear parts on a countable basis.
Choose one new squarefree generator at a time, imposing the
same local conditions and applying Theorem~\ref{T:affine}
with one generator to all previous factors. A positive-density
set of choices remains at every step. Full BSD holds at every
finite subfield of the resulting normal tower.

\paragraph{A converse.}
For each $h,g\ge1$, full BSD for $F$ on the entire lattice
of $K$ has density one in either order if and only if full BSD
for $F$ holds over every pure cubic field. Indeed every fixed
$U$ has positive weight and every pure cubic occurs in some
$R_U$. Conversely, by \eqref{eq:weil} the product attached to
a line is the restriction from its cubic field with one copy
of $F$ removed. Thus the formula on all lines implies it on
the cubic lattice. Theorem~\ref{T:affine} and the summable tail
then give density one.

\subsection{Root numbers and the rank spectrum}
For $x\in V,\ \beta\in D$ put
$b_{x,\beta}=(1-w(F_{a_x}^{(d_\beta)}))/2$, and fix a representative
$x_P$ of each line $P$ in $V$. Write $[\,\cdot\,]$ for a bit.

\begin{thm}\label{T:allsigns}
The sign arrays are precisely those given by the following formula
over $\F_2$, with \emph{arbitrary} rows
$\ell,j,v\in V^*$, $\lambda,\tau,r,s\in D^*$ and arbitrary
affine functions $A_P:D\to\F_2$. Put $\rho=r+s+rs$.
Then $b_{0,\beta}=\lambda(\beta)$ and, for $x=\pm x_P$,
\begin{equation}\label{eq:allsigns}
 b_{x,\beta}=A_P(\beta)+[x=-x_P][\ell(x)\ne0]
       +[v(x)\ne0]\rho(\beta)+[\ell(x)=0,\ j(x)=1]\tau(\beta).
\end{equation}
Each array occurs in both orders with positive limiting density,
with every rational factor of rank equal to its bit and full
BSD on the entire subfield lattice of $K$.

The resulting rank spectrum is exactly the one in
Theorem~\ref{T:interval}.
\end{thm}
\begin{proof}
\emph{Local signs.}
Use the valuation and unit rows $\ell,j$ at three on $V$,
with unit generator $2$, and valuation row $v$ at two.
For squarefree $d=d_\beta>0$ put $d'=d/3^{v_3(d)}$ and take
\[
 \lambda=[\leg{d'}3=-1],\qquad \tau=\lambda+v_3(d),\qquad
 r=v_2(d),\qquad s=[d/2^{v_2(d)}\equiv3\bmod4].
\]
Thus $\rho$ detects ramification of the quadratic character at
two. Equation~\eqref{eq:fermat} gives the first row.

Use the isogenous model $y^2=X^3+t$ with $t=16a_x^2d^3$.
Write $l=\ell(x)$ and $u=j(x)$. By
\cite[Proposition 3.1 and Lemma 3.11]{Des} the local negative
sign bits at two and three are respectively
\[
   s+[v(x)\ne0](1+\rho),\qquad
   [l=1\ \text{or}\ (l,u)=(0,0)]+(1+[(l,u)=(0,1)])\tau .
\]
Indeed $v_2(t)\equiv4+2v(x)+3r\bmod6$ and the odd part
is $(-1)^s\bmod4$. At three the valuation is $2l+3v_3(d)$
modulo six and the unit part is $7\cdot4^u(-1)^\lambda\bmod9$.
At $p\ge5$ the bit differs from the one for $F^{(d)}$ precisely
at inert primes with $v_p(a_x)\ne0\bmod3$ and $p\nmid d$.
This adds an affine function common to $x_P,-x_P$, as in
\eqref{eq:aff}. The two constant bits at three differ just
when $\ell(x_P)\ne0$. This proves \eqref{eq:allsigns}.

\emph{Realization.}
Choose the cubic layer using the prime data and rational factors
in the proofs of Theorems~\ref{T:gauss} and~\ref{T:mixture}.
Fix the three rows $\ell,j,v$. For each projective direction
in $V^*$ reserve one distinct odd inert prime and prescribe
its valuation row in that direction. These fixed tests have positive limiting weight.
The remaining inert bits are jointly fair on all lines, so we
may also fix $b_{x_P,0}=A_P(0)$, with all cubic factors of
minimal rank and full BSD. Fix one such $U$. The four rows
on $D$ are independent prescriptions of local square classes
at two and three, with $v_3(d)=\lambda+\tau$. The reserved odd
primes realize all remaining linear parts by $TT^\top=I$
as in \eqref{eq:aff}, setting the other odd inert rows on
the cubic support to zero. Apply Theorem~\ref{T:affine},
\eqref{eq:weil} and the same summable tail over $U$ as before.

\emph{Counting the negative signs.}
Measure their number in units of $q/4$. The base row gives
zero or two. If $r,s$ are dependent then $\rho$ is linear
and each row contributes an even integer. Otherwise let
$H=\langle r,s\rangle$. The weight of $\rho$ plus an affine
function is one or three for linear part in $H$, and two
otherwise, by counting the four fibers. An odd total thus
requires $\tau\notin H$ and a line where $\ell$ vanishes
and both $j,v$ are nonzero. In particular $g\ge3$.

For an odd total, every line with $\ell$ nonzero contributes
four. If $\ell\ne0$ this already gives $4n/3$. Otherwise $j$
and $v$ are each nonzero on $n/3$ lines. A line with just one
of them nonzero contributes at least two, and a line with
both nonzero contributes at least three. The lower bound is
therefore $4n/3-n/3=n$. The same bounds hold for the number
of positive signs on the nonzero rows, giving upper bound
$4(n-1)+2-n=3n-2$.

Conversely take $\ell=0$, $j=v\ne0$ and independent $r,s,\tau$.
Each of the $t=n/3$ lines with $v$ nonzero can contribute
three or five, using a linear part in $H$ and either constant
term. Each other line can contribute zero, four or eight.
With the base row this gives every odd integer from $3t$ to
$3n-2$. The even totals already follow from
Theorem~\ref{T:profile}. Finally any excess of the rank over
the number of negative signs is even by parity and
\eqref{eq:weil}.
\end{proof}

\paragraph{The two discriminant laws.}
Fix any marked $U$, possibly zero. In \eqref{eq:allsigns} take
\[
 A_P=b_{x_P,0}+\lambda+
     \sum_{\substack{p\ge5,\ p\equiv2\bmod3\\
             v_p(a_{x_P})\ne0\bmod3}}\xi_p,\qquad
 \tau=\lambda+\nu .
\]
Here $\xi_p,\nu$ are the quadratic valuation rows at $p,3$.
In the limit draw the rows independently in $D^*$, treating
$(r,s)$ as one pair. Take $\lambda$ uniform and
$\PP(\xi_p=t)=p^{\one_{t=0}/3}/(p^{1/3}+q-1)$.
Take $\nu$ uniform in the normal order. In the real order
give the zero row weight $3^{1/n}$ and each nonzero row weight one.
Give the pair $(r,s)$ weight
\[
 2^{-(2/q)\sum_{\beta\in D}c_\beta},\quad
 c_\beta=\begin{cases}
     3&r(\beta)=1,\\
     2&r(\beta)=0,\ s(\beta)=1,\\
     (2/3)[v\ne0]&r(\beta)=s(\beta)=0 .
  \end{cases}
\]
Use the actual base ranks at $\beta=0$ and the sign bits
elsewhere to obtain the limiting rank profile by \eqref{eq:weil}.
For $U=0$ the rank over $Q_D$ is zero with probability $1/q$
and $q/2$ otherwise.

Indeed \eqref{eq:kernelmass} factors over the fixed primes.
At $p\ge5$ on the cubic support a nonzero quadratic valuation
row adds $1/3$ to the normalized discriminant exponent.
At two the degree-$n$ cubic permutation representation is tame.
Twisting by a ramified quadratic character gives $n$ times
its conductor exponent, since wild inertia acts by the scalar
character and has no invariants. Unramified twists preserve
the tame exponent. This gives $c_\beta$ in both orders.

At three $K$ has the same discriminant exponent for all
quadratic rows, since unramified twists preserve inertia
and the quadratic characters occur in pairs differing by
$\chi_{-3}$. Moreover
\[
       |\disc K|=|\disc L|^2\,3^{q[\nu=0]} .
\]
Indeed the regular character of the cubic normal closure
minus twice its reflection permutation character equals
$\chi_{-3}-1$. Tensor by the quadratic characters and apply
Artin conductors, obtaining the product of the discriminant
ratios for $-3d_\beta,d_\beta$. Each contributes $3$ or
$1/3$ according as $\nu(\beta)=0$ or $1$. The same argument
for $U=0$ uses just the quadratic characters. This proves
the law.

The marginal weight of a marked $U$ is the same in both orders.
In fact, writing $t,d$ for the local dimension and different
exponent in Theorem~\ref{T:mixture} and $C(v)$ for the sum of
the displayed dyadic weights over $r,s$, it is proportional to
\[
 C(v)\,3^{-d/3^t}
 \prod_{\substack{p\ge5\\p\mid b}}
       \frac{1+(q-1)p^{-1/3}}{p^{4/3}(1+(q-1)/p)} ,
\]
where $b$ is the support outside $2,3$. Indeed at three
the normal discriminant exponent is $q$ times the exponent
$n(1+d/3^t)$ for $R_Uk$, by the same pairing of characters.
The factor after summing over $\nu$ is independent of $U$.
At each $p\mid b$ sum over the quadratic valuation row and
remove the Euler factor $1+(q-1)/p$ in \eqref{eq:kernelmass}.
The weights are summable by the previous tail bound.
Consequently the density of full BSD on the entire lattice
of $K$ is the same in both orders, since the conditional
event is determined by the fixed cubic layer up to density zero.

\section{All three contributions in a pure quartic field}
Write $G_D:y^2=x^3-Dx$ for a fixed nonzero rational $D$, reduced
modulo fourth powers to an integer. Let $R=\Q(\sqrt[4]a)$ with
$a$ positive of order four modulo fourth powers, and $K'=R(i)$.
We count $R$ or $K'$ by its own absolute discriminant.

Here is a finite test for simultaneous prescriptions. Fix any
finite list of $D$ and let $S$ consist of two and their prime
divisors. Choose exponents $0\le e_p<4$ at $S$ and odd residues
$b\bmod16,u\bmod8$. Put $a_0=\prod_{p\in S}p^{e_p}$. For
$j=1,2,3$ form the following bits, with valuations read modulo four,
\begin{equation}\label{eq:par}
 \one_{D>0}+d_2(D(a_0bu^2)^j)-1
  +\sum_{\substack{p\in S\\p\equiv3\bmod4}}
           \one_{v_p(D)+je_p=2}
  +\begin{cases}{[-1/b]}&j=2,\\{[-1/u]}&j=1,3.\end{cases}
\end{equation}
Here $[-1/v]=\one_{v\equiv3\bmod4}$. For odd $v$,
$d_2(v)$ takes values $(2,2,1,3,1,2,2,3)$ in increasing odd
residues modulo $16$, $d_2(2v)=1$ and $d_2(4A)=3-d_2(-A)$,
modulo fourth powers.

\begin{thm}\label{T:quartic}
A simultaneous array of bits occurs as the ranks of all
$G_{Da^j}(\Q)$ for some common generator $a$ on a positive
proportion of fields in either ordering if and only if it
occurs in \eqref{eq:par}. Full BSD may be required for all these factors.
For a single $D$ all eight triples occur. Thus for
$r=\rk G_D(\Q)$ each of $r,r+1,r+2,r+3$ occurs with positive
limiting density as $\rk G_D(R)$. Adjoining $i$ doubles the rank.
If $G_D/\Q$ has full BSD, in particular if $r\le1$, the same
families have full BSD over every subfield of $K'$.
\end{thm}

\begin{proof}
Write $a=a_0 b u^2$ with $b$ supported to odd exponents,
$u$ squarefree, the two coprime and prime to $S$.
By the two-isogeny calculation in \cite[Section 8, (Q1)]{Tw},
the parity of the rank of $G_A$ is the sum of
$\one_{A>0}$, the dyadic Kummer dimension $d_2(A)$ minus one,
and a bit at each prime $3\bmod4$ of valuation two modulo four.
Indeed the isogeny ratio gives parity since the two finite
$\X$-kernel sizes have square ratio by adjointness. The local
dimensions come from $x$ on $y^2=x(x^2+4A)$ and the torsion
class $A$. Outside $S$ this counts the primes of $b$ for $j=2$
and of $u$ otherwise, giving \eqref{eq:par}.

Conversely take $b>1$ squarefree in the specified residue class.
By Smith's theorem and \cite{Low}, fix such a $b$ realizing all the
bits at $j=2$ with full BSD, since these factors are quadratic
twists by $b$ of fixed curves. Now apply the same argument for
$j=1,3$ simultaneously as $u$ varies. The prescribed coprimality
and residue tests have positive density at each step.

For one $D$ set $e_p=0$ off two. Taking $e_2=0,1$ gives equal
or potentially opposite odd-index bits. Indeed their dyadic
arguments have ratio $1$ or $4$ modulo fourth powers if
$b=\pm1\bmod16$. Choose this sign for the middle bit. In the
second case one of $u^2=1,9\bmod16$ gives opposite parities by
the table. Negating $u\bmod8$ toggles both odd-index bits.

For the field count, a general fourth-power-free generator has
$a=2^s B u^2$ with $0\le s<4$, $B$ odd with odd exponents,
$b=\operatorname{rad} B$, and $u$ squarefree prime to $2b$.
Positive fourth-power classes inject over $\Q(i)$, as is seen by
taking fourth powers of Gaussian rationals with positive real
fourth power. Kummer theory recovers the cyclic subgroup and hence
the two possible generators from $K'$, which is the normal closure.
At odd primes tame inertia gives
\[
       |\disc J|^{1/m_J}=A_J b^{3/2}u,
       \qquad J=R,K',\quad m_J=[J:\Q]/2,
\]
with the dyadic factor bounded and determined by $s$, $B\bmod16$ and $u\bmod8$.
Thus each fixed admissible choice of $s,B$ and unit residue of
$u$ has positive limiting weight. The tail is summable by
$\sum_b2^{\omega(b)}b^{-3/2}<\infty$. For each fixed $s,B$
the quadratic factor is fixed and the two new factors have
ranks equal to their sign bits outside a negligible set.
These signs depend on finitely many residue conditions by
\eqref{eq:par}. This proves existence of the limiting densities
also for the full rank events.

The quartic character table gives
$\Res_{R/\Q}G_D\sim\prod_{l=0}^3 G_{Da^l}$ by the same tangent
argument as in \eqref{eq:weil}. Adjoining $i$ doubles the factors
since the quadratic twist by $-1$ is trivial. The other reflection
fields in the dihedral closure are conjugate to $R$ or conjugate to the field generated
by $(1+i)\sqrt[4]a$, whose fourth power is $-4a$. The odd factors
are then replaced by $2$-isogenous curves and the even factors
are unchanged up to isomorphism. The quadratic and biquadratic
subfields use just the base curve and the quadratic factor, with
the same doubling rule. This proves the assertions on the entire
lattice.
\end{proof}

\section{Two complementary rational descents}\label{sec:smalltower}
Put $D_a:y^2=x^3-a^2$. From now on $\mathcal P$ denotes the
primes $7\bmod12$. Define
\[
 \mathcal V=\{a\in\Q_{>0}^{\times}/(\Q_{>0}^{\times})^3:
   \operatorname{supp}(a)\subseteq\mathcal P\cup\{2,3\}\},
 \qquad \mathcal U^+=\ker(\mathcal V\to\Q_3^\times/\Q_3^{\times3}).
\]
Support refers to valuations modulo three. Up to cubes write
$a=3^l u$ with $0\le l\le2$ and $u$ a three-adic unit. Put
\[
      f(a)=\one_{\{l=2\}\,\cup\,\{l=0,\ u\equiv\pm2\bmod9\}}.
\]
This is a function on the local cube classes, since the unit
cubes are the units congruent to $\pm1\bmod9$.

For every odd prime $r\equiv2\bmod3$ let $r_*=2^i r$ where
$i\in\{0,1,2\}$ is uniquely chosen so that $r_*\equiv\pm1\bmod9$.
Set
\[
 \mathcal R_*=\{r\equiv5\bmod12\text{ prime}:
         \varepsilon=2+\sqrt3\notin\F_{r^2}^{\times3}\}.
\]
Either root gives the same test since the conjugates are inverses.
We use the rational isogeny $D_a\to D'_a:y^2=x^3+27a^2$
and its dual. Their kernels have characters
$\alpha=\chi_{-1}$ and $\beta=\chi_3$. Write $s(a)$ for the
ordered pair of their rational Selmer dimensions.

\begin{prop}\label{P:descentpair}
For every $a\in\mathcal V$ one has $s(a)=(f(a),0)$.
For $j=1,2$ and any odd prime $r\equiv2\bmod3$ one has
\[
 s(r_*^j a)=
 \begin{cases}
  (0,1-f(a)) & r\equiv5\bmod12,\quad
                   r\in\mathcal R_*\ \text{or}\ f(a)=0,\\
  (1,0) & r\equiv11\bmod12,\quad f(a)=0 .
 \end{cases}
\]
For the indicated parameters both isogenous curves
have rank equal to the sum of the two dimensions, full BSD
and trivial three-primary Tate--Shafarevich group.
The set $\mathcal R_*$ has prime density $1/6$ and contains
$5$ and $17$, with $5_*=10$ and $17_*=17$.
\end{prop}
\begin{proof}
For all $a\in\mathcal V$ the local conditions agree outside
three. Indeed at two and primes of $\mathcal P$ both characters
are nontrivial, so both local $H^1$ groups are zero by duality
and the Euler characteristic. Elsewhere the good finite
conditions away from three are unramified.

\emph{The line at three.}
Both local $H^1$ spaces have dimension one. Over $\Q_3(\rho)$,
$\rho^2=3$, the forward connecting map is represented up to
inversion by $y-3\rho a$ on $D'_a$, by its divisor
$3(0,3\rho a)-3(O)$. Restriction has degree two. A unit is a
cube there exactly when it is $\pm1\bmod\rho^3$. Indeed
$(1+t\rho)^3\equiv1+(t+t^3)\rho^3\bmod\rho^4$, and the logarithm
gives all higher digits by cubing $1+\rho^2\mathcal O$.
For $v_3(x)\le0$ write $x=3^{2s}X,y=3^{3s}Y$ with $s\le0$
and $X,Y$ units. Then $Y^2\equiv X^3\bmod9$ forces
$Y\equiv\pm1\bmod9$, giving the trivial class.

Take $x=3z$ integral at three. For $l=0$ the equation
$y^2=27(z^3+u^2)$ forces $z\equiv-1\bmod3$. If $u^2\equiv1\bmod9$,
then $v_3(y)\ge3$ and division by the cube $-\rho^3$ gives
a cube unit. For $u^2\equiv7\bmod9$ the right side divided by
$81$ is $2\bmod3$, impossible. For $u^2\equiv4\bmod9$ take
$z=-1$. A square root exists with $v_3(y)=2$, and
$u-y/\rho^3$ fails the unit test. For $l=1$ the valuation of
$x^3+3^5u^2$ is three or five, both impossible. For $l=2$
take $x=9$, $y=27Y$, $Y^2=1+3u^2$. The unit $Y-\rho u$
fails the test. This proves that the forward image has
dimension $f(a)$.

\emph{The global line.}
The dual group vanishes. Over $\Q(i)$ its kernel becomes
$\mu_3$, so restriction identifies global classes with the
anti-invariant part of the Gaussian cube classes. The local
conditions away from three force valuations divisible by
three away from $2,3$. The Gaussian integers have class
number one, their units are cubes and there is only one
prime above each of $2,3$. Thus no anti-invariant class remains.
The isogeny ratio \cite[(4.6)--(4.7)]{KS} gives the forward
dimension $f(a)$, since the kernel is odd at infinity, the
good ratios are one, and the two rational kernels have no
nonzero points. When present the forward line is represented
over $\Q(\sqrt3)$ by $\varepsilon$. Its class is anti-invariant,
so descends to $M_\alpha=\F_3(\alpha)$. It is unramified away
from three, where the local condition is now full. It is
nonzero since a cube root would have integral trace $z$
satisfying $z^3-3z=4$, which has no integral solution.

Multiplication by $r_*^j$ changes only the condition at $r$.
At either valuation one or two, tame cubic inertia fixes
on three-primary torsion just the kernel line, of character
$\alpha$ on the source and $\beta$ on the target.
For $r\equiv5\bmod12$ these signs are $+,-$. The forward image
shrinks from the unramified line to zero by \cite[(4.5)]{KS},
and the ratio is divided by three. This excludes $\varepsilon$
if $r\in\mathcal R_*$ by reduction at the inert prime,
while for $f(a)=0$ the original group already vanishes.
For $r\equiv11\bmod12$ the signs are reversed. The dual image
shrinks to zero, so the dual Selmer group stays zero and the
ratio is multiplied by three. This gives the claimed pairs. The isogeny sequences bound both $3$-Selmer
dimensions by the sum, and on one side give equality since
one isogeny Selmer group is zero. Finiteness \cite{Fin} and
the alternating pairing give the ranks and the vanishing on
both sides. Apply \cite{Low}.

\emph{The prime density.}
Put $C=\Q(\zeta_{12})$ and $\theta=\sqrt[3]\varepsilon$ real.
Then $C(\theta)/C$ has degree three, since
$\Q(\sqrt3,\theta)/\Q(\sqrt3)$ is a nonnormal cubic extension
and cannot lie in an abelian extension. The field $C(\theta)$
is Galois over $\Q$. The element $5\bmod12$ of $\Gal(C/\Q)$
has order two, inverts $\zeta_3$ and negates $\sqrt3$.
Its lifts send $\theta$ to $\zeta_3^j/\theta$ for $j=0,1,2$,
and their squares send it to $\zeta_3^{-2j}\theta$.
Two therefore have nontrivial square, precisely the noncube
condition in the quadratic residue field. Chebotarev gives
$2/12=1/6$. At $5$, $\varepsilon^3=1$ and $\varepsilon^8\ne1$.
At $17$, $\varepsilon^{96}=\varepsilon^6=8-2\sqrt3\ne1$.
\end{proof}

\subsection{A tower of optimal discriminant order}
Let $\mathcal U$ consist of the classes in $\mathcal U^+$
supported on $\mathcal P$ alone. Each prime $19\bmod36$
belongs to $\mathcal U$. Put
$\mathcal K=\Q(\zeta_3,\sqrt[3]{a}:a\in\mathcal U)$.

\begin{thm}\label{T:smalltower}
For every finite subfield $M$ of $\mathcal K$ and every $b\in\mathcal U$
one has full BSD and
\[
          \rk D_b(M)=0,\qquad \rk D_{17b}(M)=[M:\Q].
\]
In particular this holds for the two fixed curves with $b=1$.
Let $U_h$ be generated by the first $h$ primes $19\bmod36$,
$R_h=R_{U_h}$ and $K_h=R_h(\zeta_3)$. For $J_h=R_h,K_h$,
writing $d_h=[J_h:\Q]$ and $\Delta_h=|\disc J_h|$, one has
\[
 \log\Delta_h\sim \tfrac23 d_h h\log h,\qquad
 \rk D_{17}(J_h)\sim \frac{3\log3}{2}
 \frac{\log\Delta_h}{\log\log\Delta_h\,\log\log\log\Delta_h}.
\]
The first asymptotic attains the smallest possible leading
constant for $h$ independent positive rational cube classes
in either ordering.
\end{thm}

\begin{proof}
All rational factors in \eqref{eq:weil} have the claimed
ranks and full BSD by Proposition~\ref{P:descentpair} with $r=17$,
since $f$ vanishes on $\mathcal U^+$. The same scaling and
subfield proof work for both curves, giving the assertion over
every $M$ by isogeny and restriction of scalars.

Every prime away from $3$ ramified in these radical fields
contributes exponent $2d_h/3$ to the discriminant, by the
free inertia action. At $3$ the local cube classes are trivial,
so the contribution to its logarithm is $O(d_h)$.
The prime number theorem in the fixed progression gives
$\sum_{j\le h}\log r_j\sim h\log h$ for the chosen primes.
Conversely any $h$ independent positive rational cube classes
need at least $h-1$ distinct primes away from $3$, by valuations.
Even the smallest such primes have log product
$(1+o(1))h\log h$. This proves optimality. Substituting
$\log\log\Delta_h\sim h\log3$ gives the rank asymptotic.
\end{proof}

\subsection{Simultaneous curves and a count of radical fields}
Take any fixed finite nonempty list $E_i:y^2=x^3+d_i$,
$d_i\in\Z\setminus\{0\}$, and write $E_{i,b}:y^2=x^3+d_i b^2$.
Let $\alpha_i=\chi_{d_i}$, $\beta_i=\chi_{-3d_i}$ and
$\omega=\chi_{-3}$. Suppose both characters $\alpha_i,\beta_i$
are nontrivial, and that for each $i$ the sum $s_i$ of the
dimensions of the two isogeny Selmer groups at $b=1$ is at most one.
Let $S$ be the primes dividing $6\prod_i d_i$.
In the Galois group $G$ of the compositum of the quadratic
fields of $\omega$ and the $\alpha_i$, assume there is an element
$\sigma$ with
\[
              \omega(\sigma)=1,\qquad \alpha_i(\sigma)=-1
                      \quad\text{for all }i.
\]
It is unique. Let $\mathcal P_0$ be the primes outside $S$
with Frobenius $\sigma$, let $\delta=1/|G|$, and let
$\mathcal B$ be the positive cube classes supported on
$\mathcal P_0$ which are local cubes at every prime in $S$.

\begin{thm}\label{T:manysmall}
Over every finite subfield $M$ of
$\Q(\zeta_3,\sqrt[3]{a}:a\in\mathcal B)$, simultaneously
for all $i$ and all $b\in\mathcal B$, one has full BSD and
$\rk E_{i,b}(M)=s_i[M:\Q]$.
There are nested layers attaining the same optimal discriminant
asymptotic as in Theorem~\ref{T:smalltower}. For each fixed $h\ge1$
the number of fields $J=R_U$ or, separately, $J=R_U(\zeta_3)$
with $U\le\mathcal B$ of dimension $h$ and $|\disc J|\le X$ is
asymptotic to
\[
             c_h Y(\log Y)^{\delta(3^h-1)-1},
 \qquad Y=(X/C_J)^{3/(2[J:\Q])},
\]
where $c_h>0$, $C_J=3^{(3^h-1)/2}$ in the first case and $C_J=3^{3^h}$
in the second. In particular Theorem~\ref{T:smalltower} has
$\delta=1/4$.
\end{thm}

\begin{proof}
At every prime in $\mathcal P_0$ the two kernel characters have
value $-1$, so both local cohomology groups in degree one vanish.
As in the preceding proof the two Selmer groups remain unchanged.
Orient the isogeny so that the forward Selmer group vanishes.
The dual curve then has $3$-Selmer dimension $s_i$ and no
rational $3$-torsion. The rank and BSD assertions follow as
before, including all intermediate fields.

Put $A=\prod_{l\in S}\Z_l^\times/\Z_l^{\times3}$ and write
$\rho(p)\in A$ for the vector of local classes.
The pair consisting of Frobenius and $\rho$ is uniformly
distributed in $G\times A$ on primes outside $S$. Indeed both
maps factor through a fixed group of reduced residue classes,
each is surjective by quadratic class field theory and the
Chinese remainder theorem respectively, and their images have
coprime orders. In particular the primes of $\mathcal P_0$
with $\rho=0$ form a positive proportion, giving optimal nested
layers by the proof above.

To count all the fields, mark $U$ by $V=\F_3^h$.
For each prime $p$ of its support assign a nonzero row
$v_p\in V^*$ of valuations. The conditions are that these rows
span $V^*$ and
\[
                   \sum_p\rho(p)\otimes v_p=0
                            \quad\text{in } A\otimes_{\F_3}V^*.
\]
The product of the support primes is at most $Y$ by tame inertia.
At $3$ the decomposition group in the normal closure is a reflection,
since the defining classes are local cubes. Thus the real radical
algebra is $\Q_3\times\Q_3(\zeta_3)^{(3^h-1)/2}$ and the normal
algebra consists of $3^h$ copies of $\Q_3(\zeta_3)$, explaining $C_J$.
Each field has exactly $|\operatorname{GL}_h(\F_3)|$ markings
since its normal closure recovers $U$ by Kummer theory.

Ignore spanning temporarily. To impose the displayed equation,
average over the $|A|^h$ characters indexed by linear maps
$\lambda:A\to V$. The resulting multiplicative weight is
supported on squarefree products of primes in $\mathcal P_0$,
with prime value
$3^h\one_{\lambda(\rho(p))=0}-1$.
For the trivial character this is $B=3^h-1$. Wirsing's mean
value theorem and the prime number theorem in fixed progressions
give the required main term with
\[
 c_h=\frac{\displaystyle
     \prod_p(1-p^{-1})^{\delta B}
                (1+B\one_{p\in\mathcal P_0}p^{-1})}
   {|A|^h\,|\operatorname{GL}_h(\F_3)|\,\Gamma(\delta B)} .
\]
The product in increasing prime order converges to a positive
number by the same prime number theorem. For $\lambda$ of rank
$t>0$ the prime mean of the absolute values is
$\delta(1+(B-1)3^{-t})<\delta B$, so the same theorem gives
a lower order contribution. Rows not spanning lie in one of
finitely many hyperplanes and have at most $3^{h-1}-1$ choices
at each support prime. They also contribute lower order, with
only the empty support possible for $h=1$. This completes the
count.
\end{proof}

\section{Normal bases and the integral decomposition}\label{sec:integral}
Write $k=\Q(\zeta_3)$. The following integral assertion applies to
the full simultaneous family in Theorem~\ref{T:manysmall}, in
particular to the two fixed curves of Theorem~\ref{T:smalltower}.

\begin{thm}\label{integral}
For every indicated curve $E=E_{i,b}$ and every finite subfield
$M$ of the tower,
$\X(E/M)[3^\infty]=0$.
If $s_i=1$ and $K=R_U k$ is a finite normal layer, then
\[
          E(K)\otimes\Z_3\simeq\Z_3[\Gal(K/\Q)]
\]
as modules over the full group ring. There are actual points
$P_M\in E(M)$ for all finite subfields, with
$\operatorname{Tr}_{M'/M}P_{M'}=P_M$ for every inclusion.
The conjugates of $P_K$ form a basis after tensoring with $\Z_3$.
For $M=K^H$ the sums of these conjugates on the orbits of left
multiplication by $H$ form a basis over $\Z_3$ for
$E(M)\otimes\Z_3$.
\end{thm}

\begin{proof}
Put $G=\Gal(K/k)$, $\mathcal G=\Gal(K/\Q)$ and $V=\Sel_3(E/K)$.
The two isogeny characters agree over $k$ and remain nontrivial
over $K$ by odd degree, so $E[3](K)=0$. Over $\Q$ both $E$ and
its companion have $3$-Selmer dimension $s_i$, bounded above by
the isogeny sequence and below by rank. As the companion is the
$-3$ twist, quadratic restriction and corestriction give
$\dim\Sel_3(E/k)=2s_i$.

Inflation--restriction gives
\begin{equation}\label{eq:control3}
                  \Sel_3(E/k)\simeq V^G .
\end{equation}
Indeed the fixed primes split completely in $K/k$.
At primes in $\mathcal P_0$, including those supporting $b$,
both isogeny modules have zero local $H^1$ over $k$ by duality
and Euler characteristic, hence so does $E[3]$. Elsewhere
the condition is unramified and inertia is unchanged.

Nakayama gives $2s_i$ generators of $V^*$ over $\F_3[G]$.
Thus
$2s_i|G|=\rk E(K)\le\dim V\le 2s_i|G|$.
Equality makes $V^*$ free, hence $V=E(K)/3E(K)$ free by
self-duality of the regular representation. Lifting a basis
gives $L=E(K)\otimes\Z_3\simeq\Z_3[G]^{2s_i}$ by Nakayama and
equal ranks.

For $s_i=1$ the norm identifies $L_G$ with
$L^G=E(k)\otimes\Z_3$, equivariantly for conjugation. Each sign
has rank one by the two rational ranks. Lift a regular generator
over $\Z_3[\mathcal G/G]$. Its translates span $L$ by Nakayama
over $\Z_3[G]$, so $\Z_3[\mathcal G]\to L$ is an isomorphism.
For $M=K^H$, flatness gives the orbit basis of $L^H$.
Restriction embeds $\Sel_3(E/M)$ into $V^H$, of dimension
$s_i[\mathcal G:H]=\rk E(M)$. Hence $\X(E/M)[3^\infty]=0$.

Along a nested cofinal sequence of normal layers starting at
$k$, trace is onto by freeness, even on actual points since
the cokernel is killed by the relative three-power degree.
Choose an actual regular generator modulo three at $k$ and lift
successively by trace. Each lift generates after completion
by the same norm isomorphism and Nakayama. Tracing to each
intermediate field gives compatible points by transitivity.
\end{proof}

In these bases trace is the quotient of group rings, identifying
the inverse limit on normal layers with
$\Z_3[[\Gal(\mathcal L/\Q)]]$ for the full normal tower $\mathcal L$.

\paragraph{An initial point.}
For $D_{17}$ one can start with $P=(17,68)\in D_{17}(\Q)$.
The reduction at five has six points and $2P=(0,1)$ there.
Hence $P\notin 3D_{17}(\Q)$. The forward isogeny induces
a surjection on rational points since its Selmer group is
zero. Identify its target with the quadratic twist by $-3$
and carry the image of $P$ back to $D_{17}(k)$ by the twisting
isomorphism. The resulting point $P^-$ generates the negative
part at three. Since $P$ generates the positive part and two
is invertible, $P+P^-$ and its conjugate give the required
initial basis.

Let $\Omega_{E/M}$ denote the full period
in the BSD formula over $M$, including the discriminant factor
$|\disc M|^{-1/2}$ and the finite corrections to a global
invariant differential. Thus the remaining local factors
are precisely the Tamagawa numbers. Write $L^*(E/M,1)$ for
the first nonzero Taylor coefficient at one.

\subsection{The integral index of the rational factors}
In Theorem~\ref{integral} suppose $s_i=1$. Fix $b\in\mathcal B$
and put $E=E_{i,b}$, $R=R_U$, $K=R(\zeta_3)$, $k=\Q(\zeta_3)$,
$n=3^h$ and $N=(n-1)/2$. Write $u$ for the dimension of the
forward isogeny Selmer group of $E$, so $u=0$ for $D_{17b}$.
For $a\in U$ write $E_a$ for the cubic twist $E_{i,ba}$.
We normalize $\operatorname{Reg}(E/L)$ using the N\'eron--Tate
pairing multiplied by $[L:\Q]$ relative to absolute heights.

\paragraph{A character lattice.}
We give a computation that also works when only some rational
factors have positive rank. Write $\mathcal O=\Z_3[\zeta_3]$,
$\pi=\sqrt{-3}=1+2\zeta_3$, $G=\Gal(K/k)$ and $c$ for complex
conjugation. Put $\chi_a(g)=g(\sqrt[3]a)/\sqrt[3]a$ and
$[\zeta_3](x,y)=(\zeta_3x,y)$.

\begin{lem}\label{L:characterindex}
Suppose $E(K)[3]=0$, the rational ranks of $E_a$ are zero or
one and $H\subseteq U$ is the set where they are one. Suppose
$L=E(K)\otimes\Z_3$ satisfies
$\dim_{\F_3}(L/\pi L)^G\le1$. If $H$ is nonempty, write $(-1)^u$
for the sign of $c$ on this invariant line, with $u\in\{0,1\}$.
Let the image of
\[
       \mathcal O[G]\longrightarrow\mathcal O^H,\qquad
             g\longmapsto(\chi_a(g)^{-1})_{a\in H}
\]
be diagonal with entries $\pi^j$ of multiplicities $m_j$ after
an ambient basis change over $\Z_3$. Then the two cokernel
formulas in Theorem~\ref{T:integerindex} hold with these $u,m_j$.
For $H=\varnothing$ both cokernels vanish.
\end{lem}
\begin{proof}
The $\chi_a$-eigenspace on points is the image of $E_a(k)$ by
undoing cubic scaling. Its $c$-fixed points come from $E_a(\Q)$.
The operators $\sum_g[\chi_a(g)^{-1}]g$ commute with $c$, sum
to $n$ and act by $n$ on their own eigenspaces and zero on all
others. Thus both addition maps are injective and their cokernels
are killed by $n$. We may work over $\Z_3$. Each character in
$H$ has multiplicity one over $\operatorname{Frac}\mathcal O$,
since the $-3$ twist is isogenous to the rational curve.

The dual $L^\vee=\operatorname{Hom}_{\mathcal O}(L,\mathcal O)$
is cyclic over $\mathcal O[G]$ by Nakayama, since the dual of
its residue coinvariants is $(L/\pi L)^G$. Use the contragredient
action of $G$ and $c\ell(x)=\overline{\ell(cx)}$. Averaging a
generator with its signed conjugate gives one of sign $(-1)^u$.
Its annihilator is the kernel of the displayed evaluation map,
as can be checked after inverting three. Thus $L^\vee$ identifies
with the image, on which $c$ is signed coefficient conjugation.
In the dual coordinates $L$ contains $\mathcal O^H$, precisely
the sum of its character lattices since every coordinate of
the image projects onto $\mathcal O$. Consequently the quotient
is the sum of $\pi^{-j}\mathcal O/\mathcal O$ with multiplicities
$m_j$. The real basis change preserves the sign action. Each fixed
part is cyclic of order $3^{\lfloor(j+u)/2\rfloor}$ by counting
the integers $1\le i\le j$ with $i\equiv u\bmod2$ in the powers
$\pi^{-i}$. Taking fixed parts is exact at three.
\end{proof}

For any $a\in H$ the line $E_a(k)/\pi E_a(k)$ injects into
$(L/\pi L)^G$ by scaling, since a division point is unique when
it exists and so descends after untwisting. If the two rational
three-primary groups vanish, $u$ is the forward isogeny Selmer
dimension for $E_a$. Indeed on the positive and negative parts
multiplication by $\pi$ from plus to minus is the forward
isogeny after identifying the negative part with the $-3$
twist, as is seen on differentials. On lifting a generator of
sign $(-1)^u$ using $(1\pm c)/2$, this map has index $3^u$.
The isogeny Kummer sequence gives the assertion.

\begin{thm}\label{T:integerindex}
For $m_j=[t^j](1+t+t^2)^h$ there is an exact sequence
\[
 0\longrightarrow\bigoplus_{a\in U}E_a(\Q)
 \longrightarrow E(R)\longrightarrow
 \bigoplus_{j=0}^{2h}
   \big(\Z/3^{\lfloor(j+u)/2\rfloor}\Z\big)^{m_j}
 \longrightarrow0 ,
\]
where the first map adds the images under cubic scaling.
Over $k$ and $K$ the corresponding sequence is
\[
 0\longrightarrow\bigoplus_{a\in U}E_a(k)
 \longrightarrow E(K)\longrightarrow
 \bigoplus_{j=0}^{2h}
   \big(\Z[\zeta_3]/(\sqrt{-3})^j\big)^{m_j}
 \longrightarrow0 .
\]
Moreover
\[
  \operatorname{Reg}(E/R)=
       3^{(1-2u)N}\prod_{a\in U}\operatorname{Reg}(E_a/\Q),
 \qquad\operatorname{Reg}(E/K)=
             \prod_{a\in U}\operatorname{Reg}(E_a/k).
\]
\end{thm}
\begin{proof}
Here $H=U$, and $L$ is free over $\mathcal O[G]$ of rank one.
Indeed the norm on $G$-coinvariants identifies them with the
invariants by the $\Z_3[G]$-freeness above. These are free of
rank one over $\mathcal O$, so Nakayama and equal ranks suffice.
On a three-point line the evaluation image has elementary
divisors $1,\pi,\pi^2$. In the basis
$(1,1,1),(0,1,-1),(0,1,1)$, subtract the constant row from the
other two Fourier rows and take their difference and sum.
Tensor over the $h$ directions and apply Lemma~\ref{L:characterindex}.
The indices are $3^{(hn+(2u-1)N)/2}$ and $3^{hn}$ since
$\sum j m_j=hn$ and $\sum_{j\ {\rm odd}}m_j=N$.
The character projectors are self-adjoint for the absolute
height pairing, since Galois and the CM units act isometrically.
The summands are therefore orthogonal. Cubic scaling preserves
absolute heights, so the regulators acquire the factors
$n^n$ and $n^{2n}$ divided by the respective squared indices.
\end{proof}

\begin{cor}\label{T:allsha}
For either $s_i=0$ or $1$, the entire groups satisfy
\[
 \X(E/R)\simeq\bigoplus_{a\in U}\X(E_a/\Q),\qquad
 \X(E/K)\simeq\bigoplus_{a\in U}\X(E_a/k).
\]
The torsion groups have the same direct-sum decompositions.
If $s_i=1$, put $C(E/L)=\Omega_{E/L}\prod_v c_v(E/L)$ with
the product over finite places. Then
\[
 C(E/R)=3^{(2u-1)N}\prod_{a\in U}C(E_a/\Q),
 \qquad C(E/K)=\prod_{a\in U}C(E_a/k).
\]
\end{cor}
\begin{proof}
After extension to $K$ the isogeny to the restriction of
scalars, expressed using the scaling isomorphisms, has the
character table of $G$ as its matrix. With the product
polarizations the adjoint is the conjugate transpose. Both
compositions are $[n]$ by character orthogonality. The maps
induced on torsion and on Tate--Shafarevich groups are therefore
isomorphisms away from three, using Shapiro's lemma globally
and at each completion for the restriction of scalars.
At three all groups in question vanish by Theorem~\ref{integral}
and absence of three-torsion there, applied also to each twist.
This proves both decompositions. Use the product of the leading
Taylor coefficients, full BSD and Theorem~\ref{T:integerindex}
to get the assertions about periods and local factors.
\end{proof}

\subsection{All primes, all subfields and the full leading coefficient}
For $E=E_{i,b}$ in Theorem~\ref{T:manysmall} keep
$E_a=E_{i,ba}$ and write $K_U=R_Uk$. For a finite subfield $M$
of the indicated tower put
\[
 m=[M:\Q],\qquad e=[M\cap k:\Q],\qquad
 U=\{a\in\mathcal B:\sqrt[3]{a}\in Mk\}.
\]
Then $Mk=K_U$, $m=e|U|$, and $M$ is conjugate to $R_U$ if
$e=1$. Indeed in any containing normal layer the subgroup fixing
$Mk$ is an annihilator by Kummer theory. If $e=1$, the subgroup
of $\Gal(K_U/\Q)$ fixing $M$ is generated by a reflection, and
all reflections are conjugate since squaring is bijective on
$\Gal(K_U/k)$. Here $R_U$ specifies the embedding with real
radicals. Other embeddings need not be real.

\begin{thm}\label{T:globalmodule}
For every such $M$ one has isomorphisms of finite abelian groups
\[
 \X(E/M)\simeq\bigoplus_{a\in U}\X(E_a/\Q)^{\oplus e},
 \qquad
 E(M)_{\rm tors}\simeq\bigoplus_{a\in U}E_a(\Q)_{\rm tors}^{\oplus e}.
\]
In every inclusion $M\subseteq M'$ of finite subfields,
restriction on $\X$ is split injective, corestriction on $\X$
is surjective and the trace $E(M')\to E(M)$ is surjective on
actual points. For every prime $\ell$ and every normal layer,
\[
 \big(E(K_U)/E(K_U)_{\rm tors}\big)\otimes\Z_\ell
       \simeq \Z_\ell[\Gal(K_U/\Q)]^{s_i}.
\]
When $s_i=1$, the local generators can be chosen compatibly under
trace as $U$ varies. This is local freeness at every prime.
We make no assertion of a normal basis over the integral group
ring $\Z[\Gal(K_U/\Q)]$.
\end{thm}
\begin{proof}
When $k\not\subset M$, the map
\[
 E^2\longrightarrow \Res_{Mk/M} E_{Mk},\qquad
           (P,Q)\longmapsto P+[\zeta_3]Q
\]
has degree three. Its two geometric rows are $(1,\zeta_3)$ and
$(1,\zeta_3^2)$, and subtracting the first from the second
leaves the isogeny $[\zeta_3^2-\zeta_3]$ of degree three.
It therefore induces isomorphisms away from three on points
after completion, on torsion and on $\X$, by the same Shapiro
argument as in Corollary~\ref{T:allsha}. The latter two groups
have trivial three-primary parts on both sides. Applying this
over $\Q$ to each $E_a$ gives the two decompositions, including
their two-primary parts.

On $\X$ the first summand in this map gives restriction from
$M$ to $Mk$, hence a split injection. Corestriction is onto,
since it sends $-[\zeta_3]\operatorname{res}(x)$ to $x$.
Indeed after restriction this follows from
$-\zeta_3-\zeta_3^2=1$ and restriction is injective. On points
the same formula gives a section of trace.
From $Mk$ to any containing normal layer $K$ the degree is
a power of three, hence invertible on $\X(E/Mk)$. This gives
split injectivity and surjective corestriction there as well.
The trace from $K$ onto $Mk$ is surjective after tensoring with
$\Z_3$ by Theorem~\ref{integral}, since the norm on a free module
over the relative group ring maps onto its invariants.
Its integral cokernel is killed by $[K:Mk]$ and thus vanishes.
Taking $K$ to contain $M'$ and using transitivity proves all
the assertions for arbitrary inclusions.

It remains to consider local freeness for $s_i=1$ and $\ell\ne3$.
Let $\mathcal O_\ell=\Z_\ell[\zeta_3]$, $G=\Gal(K_U/k)$ and
$n=|G|$. Choose a generator modulo torsion for each $E_a(\Q)$
once and for all, and denote its image by cubic scaling by $P_a$.
By Theorem~\ref{T:integerindex} and the degree-three map above,
the completed free quotient is
$\bigoplus_{a\in U}\mathcal O_\ell P_a$. Here $G$ acts on the
$a$th summand by $\chi_a$, and complex conjugation fixes $P_a$
and conjugates coefficients. The character table identifies
$\mathcal O_\ell[G]$ with $\prod_{a\in U}\mathcal O_\ell$ since
$n$ is a unit. Under evaluation at $\chi_a$, conjugation of
coefficients together with inversion in $G$ becomes ordinary
conjugation of the value. Thus the module just obtained is
$\mathcal O_\ell[G]$ with this semilinear action. The translates of
$\zeta_3$ form a $\Z_\ell$-basis since $\zeta_3,\zeta_3^2$ are an
integral basis of $\mathcal O_\ell$. In the point coordinates
one may take the generator
$n^{-1}\sum_{a\in U}[\zeta_3]P_a$.
Under trace the new characters vanish and each old character
acquires the relative degree, proving compatibility. For
$\ell=3$ use Theorem~\ref{integral}.
\end{proof}

Let $u$ be the forward isogeny Selmer dimension for $E$,
which is unchanged for every $E_a$ by the local calculation in
Theorem~\ref{T:manysmall}. Put $t=s_i(1-2u)\lfloor m/2\rfloor$.

\begin{cor}\label{T:globalperiods}
With the normalization of Theorem~\ref{T:integerindex},
\[
 \operatorname{Reg}(E/M)
    =3^t\prod_{a\in U}\operatorname{Reg}(E_a/\Q)^e,\qquad
 C(E/M)=3^{-t}\prod_{a\in U} C(E_a/\Q)^e .
\]
\end{cor}
\begin{proof}
In rank zero the regulator is one. In rank one take a generator
$P$ of $E_a(\Q)$ modulo torsion. The index of $P,[\zeta_3]P$
in $E_a(k)$ modulo torsion is $3^u$. Indeed the degree-three map
in the preceding proof accounts for every prime except three.
At three these points span the same lattice as $P,[\sqrt{-3}]P$,
whose index is $3^u$ by the plus and minus parts in the proof of
Theorem~\ref{T:integerindex}. The absolute height pairing of
$P$ and $[\zeta_3]P$ is minus half their common squared length,
since their sum is $-[\zeta_3^2]P$. Multiplying the pairing by
two for $k$ and dividing its determinant by the squared index gives
\[
 \operatorname{Reg}(E_a/k)=
          3^{1-2u}\operatorname{Reg}(E_a/\Q)^2.
\]
Theorem~\ref{T:integerindex} gives the regulator formula in both
types of layer. The identity for $C$ now follows from the product
of the leading coefficients, the two group decompositions and full BSD.
\end{proof}

\section{Which primes can ramify?}
The condition on the support in Theorem~\ref{T:manysmall}
is forced away from the fixed primes by the two integral conclusions.

\begin{thm}\label{T:necessary}
Fix the curves of Theorem~\ref{T:manysmall} at $b=1$.
For an arbitrary $h$-dimensional space $U$ of positive rational
cube classes put $K=R_U k$, $G=\Gal(K/k)$.
Suppose for every $i$ that
\[
      \X(E_i/K)[3]=0,\qquad E_i(K)\otimes\Z_3
                 \ \text{is free over }\Z_3[G].
\]
Then every prime of the support outside $S$ belongs to $\mathcal P_0$.
For fixed $h$ the number of fields $J=R_U$ or, separately, $J=K$
of discriminant at most $X$ in absolute value whose normal layer
$K$ has these properties is
$\asymp Y(\log Y)^{\delta(3^h-1)-1}$
with $Y$ as in Theorem~\ref{T:manysmall}.
\end{thm}

\begin{proof}
Fix one $E=E_i$. Since $E[3](K)=0$, global restriction identifies
$\Sel_3(E/K)^G$ with the Selmer group over $k$ in which the
local condition at $v$ is the inverse image of the Kummer
condition at $w\mid v$ in $K$. The quotient by the original
local condition is
\[
 D_v=\ker\big(H^1(k_v,E)[3]\longrightarrow H^1(K_w,E)[3]\big)
\]
by the Kummer sequences. Only finitely many $D_v$ are nonzero
by unramified descent at good primes away from three. We have
an exact sequence
\begin{equation}\label{eq:excess}
 0\to\Sel_3(E/k)\to\Sel_3(E/K)^G
    \to\bigoplus_v D_v\to\Sel_3(E/k)^\vee .
\end{equation}
Indeed, in the sum of the local $H^1(k_v,E[3])$ over a finite
set $T$ containing the archimedean, bad, ramified and $3$-adic
places, the image $W$ of $H^1(G_{k,T},E[3])$ is its own
annihilator by \cite[Theorem I.4.10(b)]{AD} and the Weil pairing.
The same holds for the product $B$ of the Kummer images by
local Tate duality \cite[I.3.2--I.3.5]{AD}. Thus a local lift
of a tuple in $\bigoplus D_v$ lies in $W+B$ precisely when it
annihilates $W\cap B$, the localization of $\Sel_3(E/k)$.
This gives the last map and exactness.

Under the hypotheses the first arrow is an isomorphism, since
both groups are the reductions of $E(k)$ modulo three by
Theorem~\ref{integral} at $k$ and freeness at $K$.
Also every point of $E(k)$ is a norm modulo three by freeness.
By adjointness of restriction and corestriction the last map
is zero, as each $D_v$ restricts to zero. Hence every $D_v=0$.

At a good place $v\nmid3$ ramified in $K/k$, take a cyclic cubic
subextension totally ramified at $v$. In its local extension
$L/k_v$ with group $C$ one has
\[
 H^1(C,E(L))=\operatorname{Hom}(C,\widetilde E(\F_v))
                  \ \subseteq D_v
\]
by inflation and reduction, since the formal group is uniquely
three-divisible. Thus $\widetilde E(\F_v)[3]=0$.
For a support prime $p\notin S$ every $v\mid p$ ramifies.
If $p$ is inert in $k$, residue degree two makes the isogeny
kernel rational over $\F_v$. If $p$ splits, the same holds
when $\alpha_i(p)=1$. This forces splitting and
$\alpha_i(p)=-1$ for each $i$, proving the claim.

There are boundedly many label choices at $S$. The remaining
support product is $O(Y)$ by tame inertia, and each of its
primes has at most $3^h-1$ labels. The upper bound follows
from the same multiplicative count as in
Theorem~\ref{T:manysmall}. That theorem together with
Theorem~\ref{integral} gives the lower bound.
\end{proof}

\subsection{A local criterion and the leading constant}

For $E_i$ denote the local kernel in the preceding proof by
$D_{i,v}$, where $v$ is a place of $k$.

\begin{thm}\label{T:sufficient}
The two conditions on the normal layer in
Theorem~\ref{T:necessary} hold simultaneously for every $i$
if and only if the support outside $S$ lies in $\mathcal P_0$
and $D_{i,v}=0$ for every $i$ and every $v$ above $S$.
In that case $\rk E_i(M)=s_i[M:\Q]$ and full BSD holds over
every subfield $M$ of $K$.
\end{thm}

\begin{proof}
Necessity was proved above. Conversely, the stated tests give
$D_{i,v}=0$ everywhere, by unramified descent off the support
and vanishing of $H^1(k_v,E_i[3])$ at primes in $\mathcal P_0$.
Fix $E=E_i$, $a\in U$ and $E_a=E_{i,a}$.
For $\pi=1+2\zeta_3$ the cubic scaling $\iota:E_a\to E$
identifies the kernels over $\Q$, sending
$(0,\pm a\sqrt{d_i})$ to $(0,\pm\sqrt{d_i})$.
At $L=K_w$ over $F=k_v$ local duality identifies $D_{i,v}$
with the annihilator of norms modulo three. Thus norms
surject modulo $\pi$ and the Kummer maps satisfy
\[
 \partial_F(\operatorname{Tr}_{L/F}Q)
  =\operatorname{cor}_{L/F}\partial_L(Q)
  =\partial_{a,F}\big(\operatorname{Tr}_{L/F}(\iota^{-1}Q)\big),
       \qquad Q\in E(L).
\]
This includes the first local image in the second. Both have
order $\#E(F)[\pi]\cdot|\pi|_F^{-1}$ at finite places by the
formal logarithm and kernel--cokernel count on the finite
quotient. Both vanish at infinity. Hence
$\Sel_\pi(E_a/k)=\Sel_\pi(E/k)$ equivariantly for conjugation.

Over $k$ the rational isogeny $\phi_a$ followed by scaling its
target back by $\pi$ is $[\pi]$ up to sign. Quadratic restriction
and corestriction, including on the local Kummer images, identify
the two signs with the rational Selmer groups of $\phi_a$
and its $-3$ twist, the dual isogeny up to isomorphism.
Thus both dimensions agree individually with those at $a=1$.

Their sum is $s_i\le1$. As in Theorem~\ref{T:manysmall}, this
gives rank $s_i$ and full BSD for every rational factor, hence
the rank and BSD statements on the entire lattice.
Equation~\eqref{eq:excess} now identifies the invariant Selmer
group at $K$ with that at $k$. The dimension and freeness
argument of Theorem~\ref{integral} applies verbatim and proves
the two required conditions.
\end{proof}

\begin{cor}\label{T:exactcount}
Put $\kappa=2[J:\Q]/3$ for $J=R_U$ or $J=K$, and let $A,c_h$
be as in Theorem~\ref{T:manysmall}. The count in
Theorem~\ref{T:necessary} is asymptotic to
\[
 c_h\left(\sum_{\theta\ {\rm admissible}}
            C_J(\theta)^{-1/\kappa}\right)
 X^{1/\kappa}(\log X^{1/\kappa})^{\delta(3^h-1)-1}.
\]
Here $\theta$ runs over all valuation rows
$(v_l)_{l\in S}\in(V^*)^S$ together with an element of
$A\otimes_{\F_3}V^*$ specifying the unit map contributed by
primes outside $S$. Include the fixed factors
$\prod_{l'\in S,\ l'\ne l}(l')^{v_{l'}(x)}$ in the unit class
at $l$ for each $x\in V$. These data determine the local
algebras and hence the part $C_J(\theta)$ of $|\disc J|$
supported on $S$. Admissibility means that all the local
tests above $S$ in Theorem~\ref{T:sufficient} hold.
\end{cor}

\begin{proof}
For each marked basis, tensoring its cubic algebras gives the
local algebra of $R_U$, and adjoining $\zeta_3$ gives that of $K$.
Hence the fixed local data suffice. Outside $S$ the product of
the support primes is at most $(X/C_J(\theta))^{1/\kappa}$.
In the character calculation of Theorem~\ref{T:manysmall},
specifying any unit map simply multiplies the nonconstant
terms by phases. Rows outside $S$ that fail to span still
contribute lower order, even if rows at $S$ complete the span.
Each admissible choice thus has the same marked main term
at its own cutoff. Sum over these choices and divide by the
number of markings, already included in $c_h$.
The all-zero choice is admissible.
\end{proof}

\section{The maximal radical tower and infinitely many curves}
\label{sec:maximal}

Recall the local kernel $\mathcal U^+$ of
Section~\ref{sec:smalltower}. Put
$\mathcal K^+=k(\sqrt[3]a:a\in\mathcal U^+)$.
The extra dyadic direction is genuine. For example $2\cdot31\equiv-1\bmod9$ and $31\equiv7\bmod12$,
so $\sqrt[3]{62}$ belongs to the new field. The cube space $\mathcal U$ of Section~\ref{sec:smalltower} has codimension one here, by the valuation at two.

\begin{thm}\label{T:maximal}
For every finite space of positive rational cube classes $U$,
put $K=R_U k$. Then
\[
       \boxed{\quad\Sel_3(D_1/K)=0
                   \quad\Longleftrightarrow\quad U\le\mathcal U^+.\quad}
\]
On every finite subfield $M\subset\mathcal K^+$, writing
$m=[M:\Q]$, one has simultaneously for all $b\in\mathcal V$
\[
        \rk D_b(M)=m f(b),\qquad
        \rk D_{r_*^j b}(M)=m(1-f(b)).
\]
The second assertion holds for $r\in\mathcal R_*$, $j=1,2$,
and when $f(b)=0$ it holds for \emph{every} odd inert prime
$r$, including $r\equiv11\bmod12$.
All these curves satisfy full BSD and have trivial
three-primary Tate--Shafarevich groups over $M$.
The normal bases, trace statements, group decompositions and
indices of Theorems~\ref{integral}, \ref{T:integerindex}
and~\ref{T:globalmodule} hold throughout this tower.
\end{thm}

\begin{proof}
Apply Theorem~\ref{T:nonabelian} below with $b=1$.
Away from three a prime ramifies precisely on the support.
At three every noncube $a$ over $\Q_3$ has local splitting
field with group $S_3$, by the discriminant of $x^3-a$.
It cannot be unramified over $k_3$ since inertia would be
a normal subgroup of order two. This gives the equivalence.

For the simultaneous assertions use Proposition~\ref{P:descentpair}
on $b\mathcal U^+$, where the local class at three and hence
$f$ are constant. The primes above $r$ split
completely over $k$ in this tower, since every rational unit
at $r$ is a cube there. The proof of \eqref{eq:control3}
therefore applies with vanishing of the ambient $H^1$ at two
in place of splitting. All subsequent integral arguments use
only this control and the rational ranks.
\end{proof}

\begin{cor}\label{T:maxcount}
For either $J=R_U$ or $J=R_U k$, the number of fields of fixed
dimension parameter $h\ge1$ satisfying the boxed criterion and
$|\disc J|\le X$ is asymptotic to
\[
 \frac{3^h+1}{2}\ c_h\, Y(\log Y)^{(3^h-1)/4-1},
 \quad Y=(X/C_J)^{3/(2[J:\Q])},
\]
where $C_J,c_h$ are as in Theorem~\ref{T:manysmall} for $D_1$.
Among these fields the limiting proportion ramified at two
equals $(3^h-1)/(3^h+1)$.
\end{cor}
\begin{proof}
In Corollary~\ref{T:exactcount} take $S=\{2,3\}$.
For each row at two the valuation row at three must vanish,
and its unit condition fixes a unique contribution from
$\mathcal P$. The unit quotient at two is trivial. Each of the $3^h-1$ nonzero rows at two has tame inertia
of order three, giving support cutoff $Y/2$.
\end{proof}

\subsection{The leading coefficient including the dyadic correction}
Let $M\subset\mathcal K^+$ be finite, $m=[M:\Q]$, $e=[M\cap k:\Q]$ and
$U=\{a\in\mathcal U^+:\sqrt[3]a\in Mk\}$.
Take $b\in\mathcal U^+$ and $A=b$ or $A=r_*^j b$ as in
Theorem~\ref{T:maximal}. Put $\delta=0$ or $1$ respectively,
$\epsilon=\one_{\{A\in U\}}$, and let $u$ be the forward
Selmer dimension, equal to one only for the companion with
$r\equiv11\bmod12$. Define
$\tau=\delta\lfloor m/2\rfloor+(\delta-u)(m\bmod2)$ and
\[
   \nu=
   \begin{cases}
        m/3&\text{if the valuation row at two on $U$ is nonzero},\\
        m\,\one_{v_2(A)\equiv1\bmod3}&\text{otherwise}.
   \end{cases}
\]
\begin{cor}\label{T:dyadic}
With the period convention of Section~\ref{sec:integral} we have
\[
 \begin{gathered}
 D_A(M)_{\rm tors}\simeq(\Z/2\Z)^{e\epsilon},\qquad
 \prod_{v\ {\rm finite}}c_v(D_A/M)=2^{m+\nu}3^\tau,
 \qquad \Omega_{D_A/M}=\prod_{a\in U}\Omega_{D_{Aa}/\Q}^{\,e},\\
 \boxed{\displaystyle
 \frac{L^*(D_A/M,1)}
      {\Omega_{D_A/M}\operatorname{Reg}(D_A/M)}
 = 2^{m+\nu-2e\epsilon}\,3^\tau
                  \prod_{a\in U}\#\X(D_{Aa}/\Q)^{\,e}.}
 \end{gathered}
\]
In particular its three-adic valuation is exactly
$\tau$. This includes Theorem~\ref{T:smalltower}
with $r=17$, $j=1$ and $\nu=0$.
\end{cor}
\begin{proof}
Use any two of the good primes $5,11,17$ avoiding
$r$. All radicals are local cubes there, so every residue field
embeds into $\F_{p^2}$. Cubing is bijective on $\F_p$, hence
Frobenius has trace zero and square $[-p]$. Reduction kills the
prime-to-$p$ torsion after multiplication by $p+1$. Neither prime
divides the other plus one, and the greatest common divisor of
the two bounds is six. Thus all torsion is killed by two in
view of the absence of three-torsion. A rational factor has a
nonzero rational point of order two exactly when $Aa$ is a cube,
and then it has just one. Apply Theorem~\ref{T:globalmodule}.

At three the parameter is a local cube. Translating $x$ by one
on $D_1$ gives type III over $\Q_3$ and split type $\mathrm I_0^*$
over $\Q_3(\zeta_3)$ with auxiliary cubic $t^3-t$ for uniformizer
$\sqrt{-3}$. The component numbers are two and four, giving
$2^m$ in total. At a prime of $\mathcal P$ the residue degree
is odd since this prime splits in $k$. After reducing the
valuation of $A$ modulo three the types are good or nonsplit
IV, $\mathrm{IV}^*$, giving component number one.
At $r$ the positive-rank family has type IV or $\mathrm{IV}^*$
with component number three where $-1$ is a residue square
and one otherwise. There are $\lfloor m/2\rfloor$ quadratic
residue fields, with one more place of degree one for odd $m$.
This last place contributes three just for $r\equiv5\bmod12$. Indeed $r$ is inert in
$k$ and splits completely above $k$, so Frobenius pairs all
embeddings for $e=2$. For $e=1$ it acts by inversion up to
translation on a group of odd order and fixes one embedding.

It remains to compute the product at two. Over $\Q_2$ every
unit is a cube. With a zero valuation row, every completion
there has ramification index one and residue degree $f=1$ or
$2$. Up to cubes the three possible parameters are $1,2,4$.
The equations with $y$ translated by $1,2,4$ respectively
have types II, $\mathrm I_0^*$ and $\mathrm{II}^*$.
For the middle type the auxiliary cubic is $t^3+1$ over
$\F_{2^f}$, hence the component number is $2^f$.
For parameter four the translated $(a_3,a_6)$ are $(8,-32)$,
the auxiliary cubic and the next quadratic are $t^3$ and $t^2$,
and $v_2(a_6)=5$. For the other two types the component number
is one. With a nonzero row, inertia
has order three on every orbit, each completion contains
a cube root of two, and the local curve is $D_1$.
After translating $y$ by one the valuations of $a_3,a_6$
are both three. The auxiliary cubic is again $t^3+1$,
with distinct roots over the algebraic closure, giving
$\mathrm I_0^*$ and $2^f$ components. These are the tests
of Tate's algorithm \cite[Chapter IV, Section 9]{Tate}.
Summing $f$ in the ramified case gives $m/3$.
In both cases $\nu=e\#\{a\in U:v_2(Aa)\equiv1\bmod3\}$.
The rational Tamagawa products raised to power $e$ thus
multiply to $2^{m+\nu}3^{(\delta-u)m}$. The factor
$3^{(2u-\delta)\lfloor m/2\rfloor}$ in Corollary~\ref{T:globalperiods}
gives exactly the product over $M$, proving the period identity.
Full BSD and the group decomposition give the leading term.
\end{proof}

\section{Complementary ranks when the prime three is allowed}
\label{sec:complement}
Let $\mathcal L=k(\sqrt[3]a:a\in\mathcal V)$, with $\mathcal V$,
$f$, $r_*$ and $\mathcal R_*$ as in Proposition~\ref{P:descentpair}.
The primes $5$ and $17$ already give the companions $D_{10}$ and
$D_{17}$ of the fixed curve $D_1$.

\begin{thm}\label{T:complement}
For every finite subfield $M\subset\mathcal L$ put
\[
 U=\{a\in\mathcal V:\sqrt[3]a\in Mk\},\qquad
 e=[M\cap k:\Q],\qquad m=[M:\Q]=e|U|.
\]
Simultaneously for all $b\in\mathcal V$, $r\in\mathcal R_*$ and
$j=1,2$ both curves satisfy full BSD over $M$, with
\[
 \boxed{\quad
      \rk D_b(M)=e\sum_{a\in U}f(ba),\qquad
      \rk D_{r_*^j b}(M)=m-\rk D_b(M).\quad}
\]
For $b\in\mathcal U^+$ and $t=\dim_{\F_3}
\operatorname{im}(U\to\Q_3^\times/\Q_3^{\times3})$ the two ranks
are $m(1-3^{-t})/2$ and $m(1+3^{-t})/2$, respectively.
The three-primary part of $\X$ vanishes for every rational factor.
\end{thm}
\begin{proof}
Apply Proposition~\ref{P:descentpair} to the rational factors
in \eqref{eq:weil}, using the same scaling as for $F$. The
subfield description there gives $e$ copies of each factor
up to isogeny, since twisting by $-3$ preserves the isogeny class.
The last formula follows by pairing inverse classes and using
$f(a)+f(a^{-1})=\one_{a\notin\Q_3^{\times3}}$.
\end{proof}

\subsection{Selmer groups throughout the enlarged tower}
\label{sec:selplus}

Retain the notation of Theorem~\ref{T:complement}. Write
$\mathcal O=\Z_3[\zeta_3]$, $\pi=1+2\zeta_3=\sqrt{-3}$ and
$K=Mk=R_Uk$, $G=\Gal(K/k)$. For $E=D_A$ put $E_a=D_{Aa}$ and
\[
  s_E(a)=
   \begin{cases}
    f(ba)& A=b,\\
    1-f(ba)& A=r_*^jb,
   \end{cases}
       \qquad q_E(U)=\sum_{a\in U}s_E(a).
\]
Let $S_E(K)=\Sel_\pi(E/K)$ and let $E^\circ$ be the other
curve of the pair. At three identify $E^\circ$ with $E$ by
the cubic scaling defined over $\Q_3$ since $r_*$ is a local
cube. Write $E(M_v)^{\wedge}_3$ for the three-adic completion.

\begin{thm}\label{T:selplus}
For every curve and field in Theorem~\ref{T:complement},
\[
 \boxed{\quad \X(E/M)[3^\infty]=0,\qquad
              \Sel_3(E/M)=E(M)/3E(M).\quad}
\]
Adding the two localizations gives an isomorphism
\begin{equation}\label{eq:simultaneouslocal}
  \big(E(M)\oplus E^\circ(M)\big)\otimes\Z_3
     \ \xrightarrow{\ \sim\ }\
     \prod_{v\mid3}E(M_v)^{\wedge}_3 .
\end{equation}
It commutes with restriction and trace.
In the normal layer one has
\[
 S_E(K)=E(K)/\pi E(K),\qquad
 \dim_{\F_3}S_E(K)=q_E(U),\qquad
 \dim_{\F_3} S_E(K)^G=\one_{\{q_E(U)>0\}} .
\]
The $\mathcal O$-linear dual of $E(K)\otimes\Z_3$ is cyclic
over $\mathcal O[G]$. When nonzero, it has a generator of sign
$-1$ for $D_b$ and $+1$ for $D_{r_*^jb}$ under complex conjugation.
\end{thm}
\begin{proof}
\emph{One relaxed line over $k$.}
Write $c$ for complex conjugation. The kernel $E[\pi]$ over $k$
is the restriction of the forward isogeny kernel $M_\alpha$.
We identify these kernels for all $A$ by $(0,iA)\mapsto(0,iA')$
when replacing $A$ by $A'$, with $i^2=-1$.
The forward isogeny becomes $\pi$ over $k$ by scaling its target
back to $E$, and its dual becomes $-\pi$. Splitting under $c$
by quadratic restriction and corestriction therefore identifies
the two signs of $S_E(k)$ with $\Sel_\alpha(A)$ and
$\Sel_\beta(A)$, respectively. The same decomposition holds
for local Kummer conditions, since the quadratic twist by $-3$
interchanges the two isogenies up to sign. In particular
$\dim S_E(k)=s_E(1)$.

Remove just the condition at three in $S_E(k)$. The resulting
space is independent of $b\in\mathcal V$ for each of the two
families, with $r,j$ fixed in the second. Indeed at two and
above $\mathcal P$ the ambient $H^1$ vanishes, at $r$ the
multiplier is a local cube and all remaining finite places away
from three have the good unramified condition.
In the first family take $b=1$, in the second $b=2$. In
both cases the ordinary group is zero. The relaxation adds at
most one dimension, since $H^1(k_3,E[\pi])$ has dimension two
by local duality and the Euler characteristic, while the Kummer
image has dimension one by the formal logarithm and absence of
$\pi$-torsion. Interchanging $1$ and $2$ now supplies a line
inside this relaxed group, of sign $+$ in the first family and
$-$ in the second. Both lines localize nontrivially at three,
since a class vanishing there would also belong to the zero
group of the original representative.

Both constituents of $E[3]$ over $k$ are $\chi_{-1}$, which
remains nontrivial over $K$. Thus global restriction identifies
$S_E(K)^G$ with a subspace of this relaxed line, by the local
descent in \eqref{eq:control3}. The places above $r$ split completely in
$K/k$, and only three can cause a defect. In particular
$\dim S_E(K)^G\le1$.

\emph{Simultaneous localization.}
Consider the sum of the two localization maps
\begin{equation}\label{eq:simultaneousmod}
  S_E(K)\oplus S_{E^\circ}(K)\longrightarrow
                 \prod_{w\mid3} E(K_w)/\pi E(K_w).
\end{equation}
The local scaling on the $\pi$-kernels agrees with the
identification above. Thus the map is injective on
$G$-invariants. Indeed the two relaxed lines have independent
images in $H^1(k_3,M_\alpha)$ by their opposite signs, and
restriction from $k_3$ to $K_w$ is injective there since
$M_\alpha$ has no invariants in an odd-degree extension of
$k_3$. The kernel of \eqref{eq:simultaneousmod} is therefore
zero, as any nonzero module for a finite three-group in
characteristic three has nonzero invariants.

The local target has dimension $[K:k]$ by the formal logarithm
and absence of $\pi$-torsion. By Theorem~\ref{T:complement}
the two point subspaces in the source already have this total
dimension, since $q_E(U)+q_{E^\circ}(U)=|U|$. Thus the map is
an isomorphism and Kummer gives vanishing of both three-primary
groups. The point lattices and completed local groups are free
over $\mathcal O$, so reduction modulo $\pi$ and Nakayama give
\eqref{eq:simultaneouslocal} over $K$. When $M$ does not contain
$k$, take the fixed parts under $\Gal(K/M)$ and use quadratic
restriction on $\X$. This works also at split places, where
the involution exchanges the two completions. The local
scalings are defined over $\Q_3$, proving compatibility.

The same proof of the invariant bound and injectivity in \eqref{eq:simultaneousmod}
works for any Galois three-extension of $k$ unramified outside
$\{2,3\}\cup\mathcal P$ in which the places over $r$ split
completely. Thus equality
$\rk E(K)+\rk E^\circ(K)=2[K:k]$ suffices in that generality
for the same vanishing and localization conclusions over $K$.

\emph{Signs.}
When $q_E(U)>0$ the
invariants give the full relaxed line described above.
On $E(K)/\pi E(K)$ its sign is reversed because the connecting
map for $\pi$ anticommutes with $c$. Accordingly the reduction
of the $\mathcal O$-linear dual modulo $\pi$ and the augmentation
ideal is a line of the asserted sign, by duality. Lift a generator
of that sign using $(1\pm c)/2$ and apply Nakayama's lemma
over $\mathcal O[G]$. Here $c$ acts on the dual by conjugating
both the argument and the value.
\end{proof}

\subsection{Indices for every mixture of ranks}
In Theorem~\ref{T:complement} put $R=R_U$, $K=Rk$, $h=\dim U$,
$E=D_b$ or $D_{r_*^j b}$, and $u=1$ or $0$ respectively. Write
$E_a$ for the twist by $a\in U$. Let $H$ be the set of rational
rank-one factors, $q=|H|$, and $t$ the dimension of the image at
three. Define
\[
 \begin{aligned}
 P(X)&=(1+X+X^2)^{h-t}P_t(X)=\sum_i m_i X^i,\\
 P_t(X)&=
 \begin{cases}
   \sum_{i=0}^{q/3^{h-t}-1}X^i & t\le1,\\
   1+2X+X^2 &t=2,\ u=1,\\
   1+2X+2X^2 &t=2,\ u=0 .
 \end{cases}
 \end{aligned}
\]
An empty sum is zero.

\paragraph{Interpolation on five points.}
For a set $D$ in a space of cube classes write $\Lambda_D$
for the image of the $\mathcal O$-group ring of the dual
space under character evaluation on $D$. Write
$F_D\subseteq\F_3^D$ for the restrictions of affine functions.
For any set of at most five points in a ternary plane we have
\begin{equation}\label{eq:fivepoints}
 \Lambda_D=\big\{v\in\mathcal O^D:
      v\bmod\pi^2\in \F_3{\bf1}+\pi F_D\big\}.
\end{equation}
Indeed the reduction follows from
$\zeta_3^l\equiv1+(\zeta_3-1)l\bmod\pi^2$.
To isolate one point, cover the others by two lines missing
it. Group them by direction from the chosen point, with at
most two in each direction. They split into two sets of size
at most two, with distinct directions in each set, so the
required lines exist. Multiplying the two functions
$\zeta_3^{l(x)}-1$ for their affine equations $l=0$ gives
$\pi^2$ times a unit at the chosen point and zero elsewhere.
Thus $\pi^2\mathcal O^D\subseteq\Lambda_D$ as needed.

\begin{thm}\label{T:mixindex}
Both exact sequences of Theorem~\ref{T:integerindex} and both
group decompositions of Corollary~\ref{T:allsha} hold with these
data. In particular the indices and the regulator ratios depend
only on $h,t,q,u$. Precisely,
\[
 \frac{\operatorname{Reg}(E/R)}
      {\prod_{a\in U}\operatorname{Reg}(E_a/\Q)}
 =3^{hq-2\sum_i\lfloor(i+u)/2\rfloor m_i},
 \quad
 \frac{\operatorname{Reg}(E/K)}
      {\prod_{a\in U}\operatorname{Reg}(E_a/k)}
 =3^{2hq-2P'(1)}.
\]
The corresponding ratios for the periods times the finite
Tamagawa products are the reciprocals.
\end{thm}
\begin{proof}
Apply Lemma~\ref{L:characterindex} using Theorem~\ref{T:selplus}.
Splitting off the kernel of localization gives $h-t$ full
three-point Fourier factors. The remaining set $D$ consists
of the local classes selected by $f$ or $1-f$. For nonempty
$D$, \eqref{eq:fivepoints} gives the polynomial
\[
       1+(\dim F_D-1)X+(|D|-\dim F_D)X^2
\]
in any $\Z_3$-lift of a basis adapted to
$\langle{\bf1}\rangle\subseteq F_D$. This gives exactly
$P_t$, since in the plane the four or five selected points
span affinely.
The height argument now uses ranks $q,2q$. The character
isogeny and its adjoint give the full group decompositions
as in Corollary~\ref{T:allsha}, using Theorem~\ref{T:selplus}
at three. Full BSD gives the last assertion.
\end{proof}

\begin{cor}\label{C:mixterms}
Put $A=b$ or $r_*^j b$, and set $\delta=0$ or $1$ respectively.
Write $\Omega_a=\Omega_{D_{Aa}/\Q}$, $\epsilon=\one_{\{A\in U\}}$,
\[
 \begin{aligned}
 d_2&=\#\{a\in U:v_2(Aa)\equiv1\bmod3\},\qquad
 d_3=\#\{a\in U:Aa\in\Q_3^{\times3}\},\\
 \lambda_M&=\begin{cases}
     hq-2\sum_i\lfloor(i+u)/2\rfloor m_i & e=1,\\
     2hq-2P'(1)+(1-2u)q & e=2 .
   \end{cases}
 \end{aligned}
\]
For every finite $M$ as above one has
\[
 \begin{aligned}
 \X(D_A/M)&\simeq\bigoplus_{a\in U}\X(D_{Aa}/\Q)^{\oplus e},
 &D_A(M)_{\rm tors}&\simeq(\Z/2\Z)^{e\epsilon},\\[-2pt]
 \end{aligned}
\]
and the leading term in rational periods is
\[
 \boxed{\displaystyle
 \frac{L^*(D_A/M,1)}
      {\operatorname{Reg}(D_A/M)\prod_{a\in U}\Omega_a^e}
   =2^{e(d_2+d_3-2\epsilon)}3^{\delta m-\lambda_M}
                       \prod_{a\in U}\#\X(D_{Aa}/\Q)^{\,e}.}
\]
The exponent of three on the right is the exact three-adic
valuation. Restriction on $\X$ splits and corestriction is
surjective for every inclusion of finite subfields.
\end{cor}
\begin{proof}
The degree-three map and the restriction argument of
Theorem~\ref{T:globalmodule} apply by Theorem~\ref{T:selplus}.
Use the rational torsion calculation at the two good primes
in Corollary~\ref{T:dyadic}. The regulator ratio relative
to the rational product is $3^{\lambda_M}$ by
Theorem~\ref{T:mixindex} and the quadratic height calculation in
Corollary~\ref{T:globalperiods}, applied just to the $q$
rank-one factors.

It remains to multiply the rational BSD formulas. The factors
at two, at $\mathcal P$ and at $r$ were computed in
Corollary~\ref{T:dyadic}. At three write the parameter as $3^l u'$
up to cubes. For $l=0$ translating $x$ by one gives
$a_6=1-(u')^2$ and $a_4=3$. The type is III with two components
when $u'\equiv\pm1\bmod9$ and II otherwise. For $l=1,2$
the types are IV and $\mathrm{IV}^*$ respectively, with nonsplit
components since $-(u')^2$ is nonsquare modulo three
\cite[Chapter IV, Section 9]{Tate}. This gives $2^{d_3}$ at
three and proves the formula.
\end{proof}

\section{Ramification in Galois three-extensions}
\label{sec:nonabelian}

Here the vanishing test requires no choice of radicals. Write
$k=\Q(\zeta_3)$ as before.

\begin{thm}\label{T:nonabelian}
Let $L/k$ be a finite Galois extension of three-power degree.
For each $b\in\mathcal U^+$ one has
\[
 \Sel_3(D_b/L)=0\quad\Longleftrightarrow\quad
 \text{every ramified prime of $L/k$ lies over $\{2\}\cup\mathcal P$}.
\]
When the ramification condition holds, $D_b$ has rank zero
and trivial three-primary Tate--Shafarevich group over every
$\Q\subseteq M\subseteq L$. If $Mk/k$ is abelian, full BSD
holds over $M$.
\end{thm}

In fact the proof computes the dimension of the invariants.
Let $\mathcal R$ be the ramified places away from
$\{2,3\}\cup\mathcal P$. For a residue field $\F_v$ one has
\begin{equation}\label{eq:ramdefect}
 \dim_{\F_3}\Sel_3(D_b/L)^{\Gal(L/k)}
    =d_3+\sum_{v\in\mathcal R}
     \left(1+\one_{\{4b^2\in\F_v^{\times3}\}}\right),
\end{equation}
where $d_3=0$ at an unramified prime above three and
$1\le d_3\le2$ otherwise. Here $b$ is represented with valuation
zero at every $v\in\mathcal R$.

We use the following local computation. Its proof is given
in Appendix~\ref{app:localnorm}.

\begin{lem}\label{L:three}
Let $F=\Q_3(\sqrt{-3})$ and let $N/F$ be a finite Galois
three-extension of ramification index $e$ and different
exponent $d=v_N(\mathfrak D_{N/F})$. Then
\[
 d_3=\dim_{\F_3}D_1(F)/(3D_1(F)+N_{N/F}D_1(N))
 =
 \begin{cases}
  0 & e=1,\\
  2 & e=3,\ d=6,\\
  1 & e=3,\ d=4\text{ or }8,\\
  1 & e\ge9,\ 2d\le 5e-3,\\
  2 & e\ge9,\ 2d>5e-3.
 \end{cases}
\]
\end{lem}

\begin{prop}\label{P:CMzero}
Let $E/\Q$ have complex multiplication by an order in an
imaginary quadratic field $k_0$. For any number field $M$
with $Mk_0/k_0$ abelian, algebraic rank zero over $M$ implies
full BSD over $M$.
\end{prop}
\begin{proof}
We may take the order to be maximal by a rational isogeny.
Indeed for an order of conductor $f$ the subgroup killed by
the ideal $f\mathcal O_{k_0}$ is Galois stable. On a complex
lattice $\Lambda$ the quotient replaces $\Lambda$ by
$\mathcal O_{k_0}\Lambda$. Indeed locally we may scale the
proper invertible lattice to the order $\mathcal O$ itself,
and $z f\mathcal O_{k_0}\subset\mathcal O$ is equivalent to
$z\in\mathcal O_{k_0}$ by the definition of the conductor.
Put $B=Mk_0$. When $B\ne M$, a nonzero trace-zero endomorphism
interchanges the two eigenspaces in $E(B)\otimes\Q$.
Thus the rank over $B$ is zero as well.

By finiteness over number fields \cite{Fin} and the Kummer
description of the Bloch--Kato group,
$H^1_f(B,V_3E)=0$. By Shapiro this is the finite Selmer group
over $\Q$ of the representation induced from $B$. The local
conditions commute with this induction by inertia restriction
away from three and the projection formula with
$\mathbf B_{\rm cris}$ at three. Over $\overline\Q_3$ the induced
representation is the sum, for $\chi\in\widehat{\Gal(B/k_0)}$, of
\[
 \operatorname{Ind}_{k_0}^{\Q}(\psi_3\chi)\ \oplus\
 \operatorname{Ind}_{k_0}^{\Q}(\bar\psi_3\chi),
\]
where $\psi_3,\bar\psi_3$ are the two CM characters of $V_3E$.
These are the central twists of the weight-two CM theta-series
representations for the corresponding Hecke characters.
Conjugating on $k_0$ interchanges the infinity types, and taking
the Tate dual permutes the list by $\chi\mapsto\chi^{-1}$.
Every summand has zero finite Selmer group. By
Burungale--Tian \cite[Theorem 3.1]{BT} all the corresponding
central values are nonzero, hence $L(E/B,1)\ne0$.
The extension $B(E_{\rm tors})/k_0$ is abelian since both $B$
and the CM torsion field are abelian over $k_0$.
Burungale--Flach \cite[Corollaries 1 and 2]{BF} now gives full
BSD over $B$ and over $M$, using in the quadratic case the
involution of $B/M$ acting as conjugation on $k_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{T:nonabelian}]
Put $E=D_b$. The rational descent in Proposition~\ref{P:descentpair}
gives $\Sel_3(E/k)=0$ by splitting under the quadratic involution
as in \eqref{eq:control3}. The extra factor at two is harmless
since both isogeny modules have zero $H^1$ over $\Q_2$.
On $G_k$ both constituents of $E[3]$ are $\chi_{-1}$,
which stays nontrivial over every three-extension.
Consequently \eqref{eq:excess} applies verbatim and gives
\[
 \Sel_3(E/L)^{\Gal(L/k)}
       \simeq\bigoplus_v
       \left(E(k_v)/(3E(k_v)+N_{L_w/k_v}E(L_w))\right)^\vee
\]
by local duality. Vanishing of the invariants detects vanishing
of the whole module for a finite three-group.

At two and above $\mathcal P$, $-1$ is nonsquare in $k_v$,
including at two since $k_v/\Q_2$ is unramified.
Local duality and the Euler characteristic give
$H^1(k_v,E[3])=0$. At three use Lemma~\ref{L:three}, since $b$
is locally a cube. Everywhere else of finite residue characteristic
there is good reduction, and $-1$ is a residue square. In particular
$\widetilde E(\F_v)[3]\ne0$. Reduction computes the quotient
modulo three, and the norm reduces to the residue-field norm
multiplied by the ramification index. The former is onto by
Lang's theorem, so the local quotient vanishes exactly at the
unramified places. At ramified ones in $\mathcal R$ the
quotient therefore has dimension $\dim\widetilde E(\F_v)[3]$.
The division polynomial $3x(x^3-4b^2)$ gives the summands in
\eqref{eq:ramdefect}, since $-1$ and $-3$ are squares in
$\F_v$ and all cube roots of unity are present. At three
$E(k_3)[3]=0$ and the formal logarithm gives
$\dim E(k_3)/3E(k_3)=2$. Thus the local quotient dimension
$d_3$ satisfies the stated bounds.

Finally $L$ and its conjugate have compositum Galois over $\Q$
of three-power degree over $k$, with no $E[3]$-points.
Restriction from $M$ to this compositum is injective on
$H^1(M,E[3])$ by inflation--restriction and factors through $L$.
The Selmer assertion therefore descends to $M$. Apply Kummer
and Proposition~\ref{P:CMzero}.
\end{proof}

\begin{cor}\label{C:realdefect}
Take $U$ as in Theorem~\ref{T:maximal}, $K=R_U k$,
$b\in\mathcal U^+$ and put
\[
 t=\dim_{\F_3}\operatorname{im}\bigl(U\longrightarrow
                              \Q_3^\times/\Q_3^{\times3}\bigr),
 \qquad
 B=\operatorname{supp} U\setminus(\{2,3\}\cup\mathcal P).
\]
Let $s$ be $|B|$ plus the number of $p\in B$ with
$p\equiv1\bmod12$ and $2b$ a cube modulo $p$, taking $b$ a
unit on $B$. Then the dimensions of the positive and negative
eigenspaces for conjugation on
$\Sel_3(D_b/K)^{\Gal(K/k)}$ are respectively
\[
                      s+\lceil t/2\rceil,\qquad
                      s+\lfloor t/2\rfloor .
\]
In particular
\[
 \dim_{\F_3}\Sel_3(D_b/R_U)\ge s+\lceil t/2\rceil,\qquad
 \Sel_3(D_b/R_U)=0\quad\Longleftrightarrow\quad
                                    U\le\mathcal U^+ .
\]
\end{cor}
\begin{proof}
At three the local degree over $F=k_3$ is $3^t$ by Kummer theory
and injectivity under the quadratic extension. It is totally
ramified since every cubic subextension comes from a rational
class and is ramified as in Theorem~\ref{T:maximal}. For $t=1$
a nonzero valuation modulo three gives different exponent eight.
For a noncube unit normalize $a\equiv1\bmod3$, so $v_F(a-1)=2$.
Then $\lambda=\sqrt[3]a-1$ has valuation two upstairs and
$\lambda^2/\pi$ is a uniformizer. Its difference from either
conjugate has valuation two since $\sigma\lambda-\lambda$ has
valuation three. This gives different exponent four.
When $t=2$, the layer contains a cubic subextension of different
exponent eight, so its different exponent is at least $24$.
Lemma~\ref{L:three} now gives $d_3=t$. The coordinate
$T/u=-(x-1)/y$ in that proof is rational and $D_b$ is already
isomorphic to $D_1$ over $\Q_3$. For $t=1$ the norm misses the
first residue line, hence the one-dimensional quotient is
positive. For $t=2$ the whole quotient $\mathcal O_F/3$ has
one line of each sign.

The local decomposition in the proof of
Theorem~\ref{T:nonabelian} is equivariant for conjugation,
by naturality of restriction, norms and local duality.
Every split pair of primes in $B$ is interchanged and contributes
equally to the two signs by \eqref{eq:ramdefect}. At an inert
$p\in B$ both dimensions are one. Indeed $\F_p^\times$ consists
of cubes, so the full three-torsion is rational over $\F_{p^2}$,
and Frobenius has determinant $p\equiv-1\bmod3$. The quotient
by three of the finite point group has the same eigendimensions
as its three-torsion, by splitting its three-primary part under
the involution. Dualizing preserves both signs. This proves
the formulas. Finally restriction for the quadratic extension
$K/R_U$ identifies the Selmer group downstairs with the positive
part of the whole Selmer group upstairs. The bound and
Theorem~\ref{T:maximal} give the equivalence.
\end{proof}

\begin{cor}
The rank-zero and full BSD assertions hold over every finite
subfield of the compositum of all abelian three-extensions of
$k$ unramified outside $\{2\}\cup\mathcal P$, for every
$b\in\mathcal U^+$. The abelian exponents are unbounded.
The rank and three-primary conclusions extend to towers
of unbounded nilpotency class.
\end{cor}
\begin{proof}
Finite composita preserve the ramification condition. Primes
$p\equiv1\bmod3^j$, $p\equiv3\bmod4$ give cyclic extensions of
degree $3^j$ inside $k(\zeta_p)$.
For the last assertion start at $L=k$ and keep $L/\Q$ Galois
and unramified at two. Choose $p\equiv3\bmod4$ splitting
completely in the normal closure of the ray class field of
$L$ modulo $27\mathcal O_L$. This is possible by Chebotarev
since that closure is unramified at two and hence disjoint
from $\Q(i)$. Then $p\in\mathcal P$ and a prime above $p$
has a generator $a\equiv1\bmod27$. Adjoin cube roots of all
its conjugates. The classes are independent by their distinct
prime valuations, and locally cubes above three by Hensel.
The new extension is Galois over $\Q$ and adds ramification
only at $p$.
For $H=\Gal(L/k)$ the lifts permuting the chosen roots
give a copy of $H$ acting regularly on an orbit of coordinates
in the kernel. An element $g$ of order $3^j$ in $H$, multiplied
by one coordinate vector, gives order $3^{j+1}$. Repeated
commutators with its original lift act on that vector by
$(g-1)^t$, nonzero for $t<3^j$ in the regular module.
Iteration proves the assertion.
\end{proof}

\section{A rank formula for generalized dihedral extensions}
\label{sec:dihedral}

Let $L/k$ be a finite abelian three-extension, Galois over
$\Q$, with $c$ acting by inversion on $G=\Gal(L/k)$. Allow
ramification over $\{2,3\}\cup\mathcal P$ only. Write $D$ for
the decomposition group at three, $n=|G|$ and $t=[G:D]$.
In fact $D$ is inertia. A reflection in the local decomposition
group acts by inversion on $D$ and trivially on its residue
quotient, which has odd order. Likewise every rational inert
prime unramified in $L/k$ splits completely over $k$.

\begin{thm}\label{T:dihedral}
Take $b\in\mathcal V$, $r\in\mathcal R_*$, $j=1,2$ and write
$E=D_b$, $E^\circ=D_{r_*^jb}$. Over every subfield $M$ of $L$
one has
\[
  \rk E(M)+\rk E^\circ(M)=[M:\Q],\qquad
  \X(E/M)[3^\infty]=\X(E^\circ/M)[3^\infty]=0.
\]
The localization \eqref{eq:simultaneouslocal}
and the generator assertions of Theorem~\ref{T:selplus} persist.
If $b\in\mathcal U^+$ then
\[
     \rk E(L^{\langle c\rangle})=\frac{n-t}{2},\qquad
     \rk E^\circ(L^{\langle c\rangle})=\frac{n+t}{2}.
\]
The two ranks double over $L$. The same rule applies to every
subfield, using its compositum with $k$ to compute $n,t$.
\end{thm}

\begin{proof}
Put $q_A(L)=\rk A(L)/2$ for either curve $A$. The two
eigenspaces for a reflection have equal rank as $\pi$
interchanges them. Every subgroup of $G$ is normal over $\Q$,
and all reflections in each quotient are conjugate. Thus it
suffices to treat normal layers over $k$ and descend by the
quadratic argument of Theorem~\ref{T:selplus}.

\paragraph{A cyclic quotient.}
The relaxed lines and the injection \eqref{eq:simultaneousmod}
of Theorem~\ref{T:selplus} apply, since $r$ splits over $k$.
In particular $\dim S_A(L)^G\le1$ and
$\dim S_E(L)+\dim S_{E^\circ}(L)\le n$.
Suppose first that $G$ is cyclic. Then $S_A(L)$ has at most
one Jordan block. Its quotient $B[\pi]$ for
$B=\X(A/L)[3^\infty]$ therefore has at most one as well.

We claim $B=0$. On the finite group $B$ \cite{Fin} put
$(x,y)=\langle cx,y\rangle_{\rm CT}$. Since $c$ is an isometric
involution, the form is perfect and skew, hence alternating at three.
All of $\mathcal O[G]$ acts self-adjointly since the usual
adjoints $-\pi,g^{-1}$ are conjugates by $c$.

In fact for any abelian $G$ every principal image $P=aB$
inherits a perfect alternating form
\[
                (ax,ay)_a=(ax,y)=(x,ay).
\]
The two expressions show independence of both lifts. Perfection
follows by varying $y$ in $B$, and skew-symmetry again gives
alternation. Thus $P[\mathfrak m]$ is dual to
$P/\mathfrak mP$ for $\mathfrak m=(\pi,g-1:g\in G)$.
In particular $\log_3|\pi^iB|$ is even, as are its second
differences, the elementary divisor multiplicities.

Write $S=\mathcal O[G]$. If $\dim P[\mathfrak m]\le2$,
Nakayama gives $P=Sx+Sy$. Put $\lambda(s)=(x,sy)_a$.
Each cyclic submodule is isotropic by self-adjointness and
alternation at three. Thus
\[
 (ux+vy,u'x+v'y)_a=\lambda(uv'-u'v),\qquad
 P\simeq(S/I)^2,\quad I=\{s:\lambda(sS)=0\}.
\]
Indeed the radical on $S^2$ is $I\oplus I$, exactly the
kernel of $S^2\to P$ by perfection.
In dimension at most one take $y=0$, giving $P=0$.
For cyclic $G$ the single block gives this last case for
$P=B$, so $q_A(L)=\dim S_A(L)$.

\paragraph{The split places over the companion prime.}
We prove the reverse inequality for the sum by relaxing just
the places above $r$. Identify the kernels as in
Theorem~\ref{T:selplus}. The two local conditions agree
everywhere else. At three this uses $r_*\in\Q_3^{\times3}$.
At a place above $r$ the common ambient cohomology is a plane
over $\F_3$, with distinct Kummer lines for $E,E^\circ$.
Indeed $\alpha(r)=1$ and $k_r$ contains $\mu_3$. Each
$\pi$-image has dimension one since $r\ne3$ and the kernel
has order three. Its positive part for the local reflection
is the rational forward image, of dimension one for $E$ and
zero for $E^\circ$ by the computation in
Proposition~\ref{P:descentpair}.

Choose a place fixed by $c$ and translate bases of these
lines by $G$. With $R=\F_3[G]$, $\bar g=g^{-1}$, the local
sum is $R\oplus R$. Conjugation and the local Tate form,
after scaling the bases, are
\[
 c(x,y)=(\bar x,-\bar y),\qquad
 \langle(x,y),(x',y')\rangle=[1](x\bar y'-y\bar x'),
\]
where $[1]$ extracts the coefficient of the identity. Indeed
the self-duality of the one-dimensional kernel from
$\pi^\dagger=-\pi$ is symmetric, so the cup form is alternating.

The image $X$ of the relaxed group here is its own annihilator.
In the finite local sum of the argument for \eqref{eq:excess}
write $W$ for the global image and $P$ for the other local
Kummer conditions extended by zero at $r$. Then
$W^\perp=W$ by \cite[Theorem I.4.10(b)]{AD} and $P^\perp$
imposes just these other conditions by local Tate duality.
Thus $(W\cap P^\perp)^\perp=W+P$, giving the assertion by
projection. In particular $\dim X=n$.

For $z=(x,y)\in X$ the vanishing of $\langle z,gcz\rangle$
for every $g$ gives $xy=0$. The first projection of $X$ is
an ideal $I$ of $R\simeq\F_3[T]/(T^n)$, hence principal and
stable under the bar. By self-annihilation,
$X\cap(0\oplus R)=0\oplus\operatorname{Ann}(I)$.
Take $z$ with $x$ generating $I$. Then $xy=0$ puts $(0,y)$
in $X$, and hence $(x,0)$ in $X$. Thus $X$ is the sum of
its intersections with the two axes. These are the images
of the two ordinary Selmer groups, proving the lower bound $n$.
Consequently
$q_E(L)+q_{E^\circ}(L)=n$.

For arbitrary abelian $G$ partition its characters by kernel.
Each part is the primitive contribution for a cyclic quotient,
computed by subtracting the preceding layer for nontrivial
quotients. The sum of the two multiplicities over each part is
therefore its cardinality. This proves the rank sum for all $G$.
Theorem~\ref{T:selplus}, specifically the injection
\eqref{eq:simultaneousmod} with ranks now filling the target,
gives the vanishing, localization and generator assertions.

\paragraph{Individual ranks.}
Return to cyclic $G$ of order $3^h$, and let $L_i$ have degree
$3^i$ over $k$. Write $q_i=q_A(L_i)$.
The cyclic dual over $\mathcal O[G]$ implies that each
character occurs at most once after extending scalars to
$\overline\Q_3$. Since the primitive characters of order
$3^i$ form two orbits of size $3^{i-1}$ over $k_3$,
\begin{equation}\label{eq:diincrements}
      q_i-q_{i-1}\in\{0,3^{i-1},2\cdot3^{i-1}\}.
\end{equation}
Whenever three splits completely in $L_i/k$, the two invariant
Selmer groups are the original groups over $k$, since there is
then no local defect. One is zero, hence its whole Selmer group
is zero. Thus $q_i=3^i q_0$ by the rank sum.

For $b\in\mathcal U^+$ we compute parity directly. Write $e$
for the order of inertia at three in $L_i/k$ and take $A=E$.
In a single Jordan block the signs under $c$ alternate from
the invariant line, since $g^{-1}-1\equiv-(g-1)\bmod(g-1)^2$
for a generator $g$. The two point modules modulo $\pi$
start with signs $-,+$ and their lengths $q_i,3^i-q_i$ sum
to an odd number. By \eqref{eq:simultaneouslocal} their signed
dimension (positive minus negative) is that of the local product.
The exchanged places cancel. At the unique fixed place $w$ put
$B=(L_i)_w$ and $M=E(B)^{\wedge}_3$. We claim
\begin{equation}\label{eq:paritylocal}
     (-1)^{q_i}
       =\dim^+ (M/\pi M)-\dim^- (M/\pi M)
       =(-1)^{(e-1)/2}.
\end{equation}

Indeed $B$ is totally ramified of degree $2e$ over
$\Q_3$ and locally $E=D_1$ up to rational scaling. Use the
good model of Appendix~\ref{app:localnorm} after adjoining
$u^2=\pi$. The reduction has order prime to three. Thus
$M$ is the formal subgroup in the rational coordinate
$z=T/u=-(x-1)/y$, where $v_B(z)\ge j_0=(1-e)/2$
since $v_{B(u)}(u)=e$. Put $M_j=\{v_B(z)\ge j\}$.
The quotient $M_j/M_{j+1}$ is a residue line of sign $(-1)^j$, as the involution
is tame. Choose $j\gg0$ of the same parity as $j_0$.
Then $M/M_j$ has signed length zero, as does $\pi M/\pi M_j$,
where signed length is the difference of the two $\Z_3$-lengths.
It follows by additivity that $M/\pi M$ has the same signed
length as $M_j/\pi M_j$. The formal logarithm identifies
the latter with $\mathfrak m_B^j/\mathfrak m_B^{j+e}$,
of signed length $(-1)^j$, as claimed.

After the split layers, $e$ triples at each step. By
\eqref{eq:paritylocal} each such increment is odd and by
\eqref{eq:diincrements} it must equal $3^{i-1}$.
This proves the formulas for cyclic $G$. Partitioning the
characters of arbitrary $G$ by kernel again, those trivial
on $D$ contribute nothing to the first rank. In every other
part the last step of the cyclic quotient is ramified, so
exactly half the characters occur. This gives $(n-t)/2$.
\end{proof}

\subsection{A formula for every local twist}
\label{sec:localrank}

In the notation of Theorem~\ref{T:dihedral} choose $w\mid3$ fixed by $c$ and put
$W=\{a\in\Q_3^\times/\Q_3^{\times3}:\sqrt[3]a\in L_w\}$.
Local Kummer theory identifies $W$ with
$\operatorname{Hom}(D,\mu_3)$. Indeed a local reflection
inverts both $D$ and $\mu_3$, and the invariant cube classes
of $k_3$ come from $\Q_3$ by restriction and norm.

\begin{thm}\label{C:localrank}\label{P:localmodule}
Take $A=E$ or $E^\circ$ with $u=1$ or $0$, respectively.
For every $b\in\mathcal V$ one has
\[
 \boxed{\qquad
 \rk D_b(L^{\langle c\rangle})
     =\frac{n-t|W|}{2}+t\sum_{a\in W}f(ba).
 \qquad}
\]
In particular if $D$ is noncyclic then the rank is
$(n-t)/2$ for every $b$. The companion rank is the complement
in $n$, and the same rules apply in all subfields as before.

Write $\widehat D$ for the character group with values in
$\overline\Q_3^\times$, so $W=\widehat D[3]$.
With $F=L_w$, there is a decomposition
of $E(F)^{\wedge}_3$ into two $\mathcal O[D]$-lattices
$P_E,P_{E^\circ}$ stable under $c$, with
$A(L)\otimes\Z_3=\operatorname{Ind}_D^G P_A$.
Here $c$ acts by inversion on the group ring and by the given
involution on $P_A$. The local character set $H_A\subseteq\widehat D$
of $P_A$ has multiplicity one. On $W$ it is selected by
$f(ba)$ for $E$ and by $1-f(ba)$ for $E^\circ$.
At every order $3^i\ge9$ it contains exactly one character of each
inverse pair and is invariant under multiplication by $W$.
\end{thm}

\begin{proof}
Put $P=E(F)^{\wedge}_3$, identifying the two curves at three.
The joint lattice is $\operatorname{Ind}_D^G P$ by
\eqref{eq:simultaneouslocal}. Its projection onto either curve
acts separately on the copies of $P$. Indeed over the integers of
a splitting field the $\lambda$-eigenlattice of $D$ on $P$ has
rank one by the logarithm and normal basis theorem. Its induction
to $G$ is the entire $\lambda$-eigenlattice on the product, and
is cyclic over the local group ring of $G$. It cannot split.
Thus the projection is zero or identity there, which proves the
assertion after inverting three and hence integrally.

The two summands of $P$ are uniquely distinguished by the
signs $(-1)^u$ on $(P_A/\pi P_A)^D$ whenever nonzero, since induction identifies
these with the global invariants on points modulo $\pi$.
Indeed a projection between two
decompositions onto the summand of matching sign is injective
modulo $\pi$ since its kernel has zero invariants. Reversing the
roles gives equality of ranks, hence equality of the summands
by multiplicity one and saturation. This description commutes
with passage to fixed parts for subgroups of $D$, since these
inject modulo $\pi$ by saturation.

For $a\in W$ choose a representative in $\mathcal V$, possible
since $2,3$ generate the local classes. Choose a $c$-fixed
cube root in $F$, possible by odd cardinality. Cubic scaling identifies the local
lattices for $ba$ and $b$, twisting the action by the character
$\chi_a$ as in Lemma~\ref{L:characterindex}. This leaves the
two signs modulo $\pi$ unchanged, so the multiplicity of
$\lambda$ for $ba$ equals that of $\lambda\chi_a$ for $b$.
Taking $\lambda=1$ gives the assertion on $W$ by
Proposition~\ref{P:descentpair}, since $(P_A)^D$ gives the
completed points over $k$ by induction.

It remains to show that exactly one of $\lambda,\lambda^{-1}$
occurs at orders $3^i\ge9$. The claimed rank formula will
follow by counting the characters, since
$\rk A(L)/2=t|H_A|$. This also proves the assertion for
noncyclic $D$, when $W$ is the full plane with four ones of $f$.

\paragraph{A cyclic local quotient.}
For such $\lambda$ let $\Delta_i$ be the quotient cut out by
$\lambda$, and $\Delta_s$ its quotient of order $3^s$ for $1\le s\le i$.
Write $L^{(s)}$ for the fixed field in $L$ of $\ker(D\to \Delta_s)$,
and
$Q_b(s)=\rk D_b(L^{(s)})/(2t)$.
Induction of the local module identifies this number with
$|H_E\cap\widehat \Delta_s|$. Thus $Q_b(s)-Q_b(s-1)$ for $s\ge2$
is divisible by $3^{s-1}$, by the two orbits of primitive
characters over $k_3$. Also $Q_1(s)=(3^s-1)/2$ by
Theorem~\ref{T:dihedral}.

By local reciprocity $D$ is a quotient of the principal units
$\mu_3(1+\pi^2\mathcal O)$, since the extension is totally
ramified. The logarithm on the second factor gives one negative
direction. Thus $D$ is cyclic or a product of a cyclic group
with $C_3$. Every cyclic quotient of order at least nine kills
$\mu_3$ on passage to its first cubic layer, which therefore
comes from the unique free negative direction. This is the
anticyclotomic tower of $k$. Indeed $k$ has class number one,
so the pro-three ray class limit at three is the local principal
units modulo $\mu_3$. Its negative quotient is totally ramified,
with first field $k(\sqrt[3]3)$ since its Kummer class is rational
and unramified outside three. Hence $\widehat\Delta_s[3]=\langle3\rangle$.

Fix $s\ge2$ and write $B$ for the completion of
$L^{(s)}$ at three, $B'=B(\sqrt[3]2)$. Then $B'/B$ retains
break one from $k_3(\sqrt[3]2)/k_3$ of Corollary~\ref{C:realdefect}. Indeed the compositum over $k_3$ is totally ramified
by the reflection argument. Its upper groups above one project
trivially to the weak cubic by compatibility with quotients.
Thus the lower groups from two onward intersect
$\Gal(B'/B)$ trivially, proving the assertion by compatibility
of lower numbering with subgroups.

In the common $H^1(B,M_\alpha)$ the three Kummer spaces for
$D_1,D_2,D_4$ contain the corestriction of their common
Kummer space over $B'$. This has codimension at most one
in each. It suffices by equality of dimensions to check
that the norm on $D_1$ has index at most three.
Use the good model and odd formal parameter $T$ of
Appendix~\ref{app:localnorm}, after adjoining $\upsilon^2=\pi$.
The different exponent of $B'/B$ is four, so that of
$B'(\upsilon)/B(\upsilon)$ is six by the tame quadratic steps.
For every odd target depth $j\ge3$ use source depth $3j-4$.
The trace is onto on these graded pieces by the trace ideal
formula, since
\[
 \left\lfloor\frac{3j-4+6}{3}\right\rfloor=j,\qquad
 \left\lfloor\frac{3j-3+6}{3}\right\rfloor=j+1.
\]
Projecting to anti-invariants preserves surjectivity.
The nonlinear terms in the formal norm have target depth
at least $3j-4>j$, since their degree is at least three.
Completeness leaves only the first graded piece of order
three. The reduction group has order prime to three, proving
the index bound.

\paragraph{Counting the higher orders.}
Modulo the nonunit line every $b$ is represented by $1,2,4$.
These twists have identical conditions away from three.
Intersecting the local conditions at the $t$ places above
three therefore gives $|Q_b(s)-Q_1(s)|\le1$, using
Theorem~\ref{T:dihedral}. The same holds at $s=1$ by the
elementary characters, since every translate of the nonunit
line contains one or two ones of $f$. Successive changes of
this difference are divisible by $3^{s-1}$, so the difference
is constant. Hence each of the two curves contributes
$3^{i-1}$ primitive characters on $\Delta_i$. These constitute
one orbit, proving the assertion on inverse pairs.
Writing $m$ for the multiplicity on $\widehat D$, apply this
also to every twist by $a\in W$ to get
\[
 m(\lambda\chi_a)+m(\lambda^{-1}\chi_a)=1
   =m(\lambda\chi_a)+m(\lambda^{-1}\chi_a^{-1}).
\]
As $\lambda$ varies, the last two arguments of $m$ differ by
multiplication by $\chi_a$, since $\chi_a^3=1$. This proves
the invariance.
\end{proof}

For background on anticyclotomic towers see \cite{BKNO}.
For cyclic $D$ of order at least nine and at each positive
anticyclotomic level, $W=\langle3\rangle$. Thus the formula
for $b=3^l u$ with $u$ a three-adic unit simplifies to
\[
 \rk D_b(L^{\langle c\rangle})
       =(n-t)/2+t\one_{\{u\equiv\pm2\bmod9\}} .
\]

\subsection{Trace and restriction for the complementary curves}
\label{sec:tracerestrict}

Take $E,E^\circ$ in either order in Theorem~\ref{T:dihedral}.
Use $H^1$ for the Weil--Ch\^atelet group.

\begin{thm}\label{T:tracedual}
For every inclusion $M\subseteq M'$ of subfields of $L$
there is a perfect pairing of finite three-groups
\[
 \frac{E(M)}{\operatorname{Tr}_{M'/M} E(M')}
 \ \times
 \ker\big(H^1(M,E^\circ)\longrightarrow H^1(M',E^\circ)\big)
       \ \longrightarrow\ \Q_3/\Z_3.
\]
In particular trace on points of one curve is onto precisely
when restriction on torsors of the other is injective.
More generally write $\Gamma=\Gal(L/\Q)$,
$L_A=A(L)\otimes\Z_3$ and $P^\vee=\operatorname{Hom}_{\Z_3}(P,\Z_3)$
with contragredient action. There is an exact sequence of
$\Z_3[\Gamma]$-lattices
\[
 0\longrightarrow L_{E^\circ}\longrightarrow\Z_3[\Gamma]
      \longrightarrow L_E^\vee\longrightarrow0 .
\]
For every subgroup $J\le\Gamma$ and every $i\in\Z$ there is
a perfect pairing of finite three-groups
\[
 \widehat H^i(J,E(L))\times\widehat H^{1-i}(J,E^\circ(L))
                  \longrightarrow\Q_3/\Z_3 .
\]
\end{thm}
\begin{proof}
Write $P^\flat=\operatorname{Hom}_{\mathcal O}(P,\mathcal O)$,
with $(g\lambda)(x)=\lambda(gx)$ for $g\in G=\Gal(L/k)$ and
$c$ conjugating argument and value. By Theorem~\ref{C:localrank}
the point lattices have complementary character sets $H,H^\circ$.
Cyclicity gives $L_E^\flat=\Lambda_H$, the projection of
$\mathcal O[G]$ to $H$, with generator sign $(-1)^u$ by
Theorem~\ref{T:selplus}. Indeed the annihilator is determined
after inverting three. On the group ring use coefficient
conjugation and inversion with sign $(-1)^{u+1}$ for $c$.
The perfect pairing $[1](xy)=|G|^{-1}\sum_\chi x_\chi y_\chi$
identifies the kernel of projection to $H$ with the transpose
dual of $\Lambda_{H^\circ}$, hence with $L_{E^\circ}$.
The quotient is $L_E^\flat$ with $c$ negated.

This quotient identifies with $L_E^\vee$ by sending $\lambda$
to the coefficient of $\pi$ in $\lambda(cx)$. Indeed
$cgc=g^{-1}$ gives the contragredient action, and conjugation
negates this coefficient. The coefficient pairing on
$\mathcal O=\Z_3+\pi\Z_3$ is unimodular. Finally $1+\pi$ and
its signed conjugate form a $\Z_3$-basis of $\mathcal O$,
so their $G$-translates give the regular lattice of $\Gamma$.

For any $\Z_3[J]$-lattice $P$, the Pontryagin dual of
$\widehat H^i(J,P)$ is $\widehat H^{-i}(J,P^\vee)$.
Indeed dualizing the complete bar complex, obtained by splicing
the bar resolution to its dual, gives degree $-1-i$ with
coefficients $P^\vee\otimes\Q_3/\Z_3$. The exact sequence
from $\Z_3\subset\Q_3$ shifts this to $-i$, since rational
Tate cohomology vanishes. The regular middle term in our
sequence shifts the degree once more. Completion retains
the three-primary Tate groups by flatness. There is no other
part. On a Sylow two-subgroup generated by a reflection $c'$,
for $c'P=\pm P$ we have $(1\pm c')[-\zeta_3]P=P$.
This kills both cyclic Tate groups, so restriction and
corestriction give the assertion for $J$.

Apply degree zero in the normal layer $K=M'k$, with
$J=\Gal(K/M)$. If $K\ne M'$, the same reflection calculation
gives surjective trace to $M'$ and injective restriction
on torsors by inflation--restriction. Hence the trace image
and the restriction kernel are unchanged on replacing $M'$ by
$K$, giving the first pairing. For later use, if $k\not\subseteq M$
take a reflection fixing $M$. The completed trace quotient
is the positive part of the one for $K/Mk$, since trace to
$M$ factors through the operator $1+c'$ and two is a unit.
\end{proof}
\subsection{All trace quotients in the generalized dihedral tower}
\label{sec:traceall}

Retain the two choices of $A,u$ in Theorem~\ref{C:localrank}.
Consider any two fields $M\subseteq M'$ in the tower and put
$L=M'k$, $L_0=Mk$. Denote the two decomposition groups by
$D\twoheadrightarrow D_0$ and the local cube spaces by
$W\supseteq W_0$. Set
\[
 t_0=[L_0:k]/|D_0|,\qquad
 h=\log_3|D^3|,\quad h_0=\log_3|D_0^3|,\qquad
 Q=\rk A(L_0)/(2t_0).
\]
Put $K=L^{D^3}$ and $K_0=K\cap L_0=L_0^{D_0^3}$.
These two fields have elementary decomposition groups at three.

\begin{thm}\label{T:traceall}
On actual points the map
$\nu_L=\pi^{-h}\operatorname{Tr}_{L/K}:A(L)\to A(K)$
is well defined and onto. For every inclusion,
\begin{equation}\label{eq:normpreimage}
 \operatorname{Tr}_{L/L_0} A(L)
    =\pi^{h-h_0}\nu_{L_0}^{-1}
              \big(\operatorname{Tr}_{K/K_0}A(K)\big).
\end{equation}
In particular if $W=W_0$ the image is $\pi^d A(L_0)$,
$d=h-h_0$. In that case for $k\not\subseteq M$ one has
\[
 \operatorname{Tr}_{M'/M}A(M')
   =3^{\lfloor d/2\rfloor}
       \begin{cases}
          A(M)&d\text{ even},\\
          \widehat\phi A'(M)&d\text{ odd},
       \end{cases}
\]
where $\phi:A\to A'$ is the forward isogeny.
Moreover $(\ker\nu_L)\otimes\Z_3$, as an $\mathcal O[G]$-lattice
with conjugation, is independent of $b$ for either family,
and of $r,j$ for the companions.
\end{thm}

\begin{proof}
Put $J=\Gal(L/L_0)$. In the induced module each orbit of $J$
gives one copy of the trace for $D\to D_0$. Indeed taking a
vector on one coset and summing over $J$ gives at that coset
its norm under $J\cap D$, and the other coordinates are its
translates. There are $t_0$ orbits. One is fixed by $c$ and
the others are exchanged in pairs.

We work locally. The dual of $P_A$ is the image $\Lambda_H$
of $\mathcal O[D]$ on $H=H_A$, with generator sign $(-1)^u$
by the invariant line as in Theorem~\ref{T:tracedual}.
For a subgroup $I$ with quotient $D'$ let
$\Lambda'$ be evaluation on $H\cap\widehat D'$ and
$Z\subseteq\Lambda'$ the elements extending by zero to
$\Lambda_H$. The trace quotient is
\begin{equation}\label{eq:dihedralnorm}
           (P_A)^I/N_I P_A=(\Lambda')^\flat/(|I| Z^\flat).
\end{equation}
Indeed invariants are dual to projection onto these coordinates,
and norm is projection times $|I|$. Functionals on $Z$ extend
to $\Lambda_H$ by saturation.

By the local description in Theorem~\ref{C:localrank}, $D$
is cyclic or $C_{3^{h+1}}\times C_3$. Use $X$ for a generator
of the long factor, and $Y$ for the other generator if present.

\emph{Removing the higher orders.}
At each order $3^i\ge9$ the selected characters are exactly the
roots on $X$ of one polynomial
$p_i(X)=X^{3^{i-1}}-\zeta_3^{\pm1}$,
with every value on $Y$, by Theorem~\ref{C:localrank}.
Pass first to the intermediate quotient with character group
$\widehat D_0 W$. This cuts off precisely the orders indexed by
$h_0+2\le i\le h+1$. Indeed $\widehat D_0W$ consists of
all characters killed by $3^{h_0+1}$ by inclusion and order.
To vanish on the removed characters is to
be divisible by the product of their $p_i$, by monic division
in each coefficient of $1,Y,Y^2$ when $Y$ is present.
On the remaining characters each factor is a constant of
valuation one at $\pi$. The supported sublattice of the upper
evaluation lattice is therefore $\pi^{h-h_0}$ times the
intermediate evaluation lattice. By \eqref{eq:dihedralnorm}
the point trace has the same scalar image, since the degree is $3^{h-h_0}$.

Thus for $L'=KL_0$ the image is $\pi^{h-h_0}A(L')$ after
completion. Taking $L_0=k$ gives surjectivity of $\nu_L$.
If $W=W_0$ the remaining step is split at three.
For $k\not\subseteq M$ take positive parts as in
Theorem~\ref{T:tracedual}. For odd $d$ this uses that scaling
$A'$ to $A$ over $k$ identifies its points over $M$ with the
negative part, and composing this scaling with $\pi$ gives
$\widehat\phi$ up to sign as in Lemma~\ref{L:characterindex}.
The divisions on actual points are unique as there is no
three-torsion, and equality after completion suffices since
the subgroups in question have three-power index.

\emph{The kernel of the normalized trace.}
By transitivity,
\[
 \nu_{L_0}\operatorname{Tr}_{L'/L_0}
          =\operatorname{Tr}_{K/K_0}\nu_{L'}.
\]
It remains to show that trace from $L'$ to $L_0$ is onto
on the kernels of $\nu$. The target kernel is the fixed
part of the upper one since $\Gal(L'/K)\simeq\Gal(L_0/K_0)$. In the local module for $L'$ the
dual of this kernel is evaluation on just the higher orders.
Indeed the kernel is saturated and its rational characters
are exactly those nontrivial on the cubes of the decomposition
group. Dualizing the inclusion therefore gives this projection.

If the kernel is nonzero and the local step is nontrivial,
the intermediate character group $\widehat D_0W$ is the
direct product of the cyclic group $\widehat D_0$ of order
at least nine and one more line. Choose $Y$ for the kernel
of the local quotient onto $D_0$. Evaluation on the higher
orders is then
\begin{equation}\label{eq:highereval}
 \mathcal O[X]\big/\Big(\prod_{i=2}^{h_0+1}p_i(X)\Big)
                              \ \otimes_{\mathcal O}\mathcal O[C_3],
\end{equation}
since every value on $Y$ occurs. Hence the kernel and its
dual are free over the local relative group ring. Norm is
onto the invariants, also when the local step is trivial.
Summing over the orbits of places gives the result globally.
Transitivity and the scalar image from $L$ to $L'$ now give
\eqref{eq:normpreimage}.

Finally the dual of the completed kernel is projection of
$\mathcal O[G]$ to the characters of local order at least
nine occurring on the curve, with generator sign $(-1)^u$.
After adjoining $\sqrt[3]2,\sqrt[3]3$ all $b$ give the same
higher characters by the twisting rule and invariance under
$W$ in Theorem~\ref{C:localrank}. Restricting to the characters
factoring through $G$ proves this on $L$. The companions use
the complementary set, proving the last assertion.
\end{proof}

Put $S=H_A\cap W$, $B=S\cap W_0$, and $r=|B|$.
For a set $Y$ let $\rho(Y)$ be the dimension of the affine
functions restricted to $Y$, with $\rho(\varnothing)=0$.
The following lists require only affine ranks. In them
$[x]_j$ means $j$ repetitions of $x$.
For $r>0$ put $\alpha=\rho(B)$,
$\beta=\rho(S)-\rho(S\setminus B)$, and
$\eta=\one_{\{\one_B\in F_S\}}$ with $F_S$ as in \eqref{eq:fivepoints}.
Set
\[
 a=(0,[1]_{\alpha-1},[2]_{r-\alpha}),\qquad
 b=\begin{cases}
  a & B=S,\\
  (2-\eta,[1]_{\beta-\eta},[2]_{r-1-\beta+\eta}) & B\ne S .
 \end{cases}
\]
Use empty lists for $r=0$. Form the pairs
\[
 (\ell_i,\epsilon_i)=
 (h-h_0+2\dim(W/W_0)+a_i-b_i,\ u+h_0+a_i).
\]
Append $(h-h_0,u+j)$ for $0\le j<Q-|B|$.

\begin{cor}\label{C:traceindices}
If $k\subseteq M$, the trace quotient
$A(M)/\operatorname{Tr}_{M'/M} A(M')$ is
\[
                     \bigoplus_i(\mathcal O/\pi^{\ell_i})^{t_0}.
\]
Otherwise it is
\[
  \bigoplus_{i,\,s=0,1}
  (\Z/3^{d_{is}}\Z)^{(t_0+(-1)^s)/2},\qquad
  d_{is}=\#\{0\le j<\ell_i:j\equiv\epsilon_i+s\bmod2\}.
\]
\end{cor}
\begin{proof}
First compute the trace for $K/K_0$, in the local coordinates
of \eqref{eq:dihedralnorm}. On $\F_3^B$ take a basis
starting with $\one_B$ when $r>0$, adapted to $F_B$ and
its $\beta$-dimensional subspace of functions extending by
zero to affine functions on $S$. The latter contains $\one_B$
precisely when $\eta=1$. In any $\Z_3$-lift, $\Lambda_B$ has
exponents $a_i$ by \eqref{eq:fivepoints}. For
$\Lambda_S\cap\mathcal O^B$ the first two digits must extend
by zero as constant and affine functions respectively. When
$B\ne S$ the first digit must vanish. Ordering the remaining
basis vectors within $F_B$ with the zero-extendible ones first
therefore gives the list $b_i$. Thus the local lengths are
$2\dim(W/W_0)+a_i-b_i$, with signs $(-1)^{u+a_i}$ on
the target generators.

After completion split $\nu_{L_0}$ on the fixed place by
lifting a basis with prescribed signs using $(1\pm c)/2$. Since $c\pi c^{-1}=-\pi$, this adds
$h_0$ to the sign exponents. On the kernel of $\nu_{L_0}$
there is no intermediate trace loss. Its local dual has
the form \eqref{eq:highereval} with the last factor omitted
if $D_0$ is cyclic. Modulo $\pi$ use successive powers of
$X-1$ and, if present, $Y-1$. Conjugation is triangular with
signs $(-1)^{u+j}$ in total degree $j$. Since the second
factor has odd size, this gives the same sign counts as
$0\le j<Q-|B|$. Dualizing preserves generator signs.
Formula~\eqref{eq:normpreimage} adds $h-h_0$ to all lengths.
There are $t_0$ copies. For $k\not\subseteq M$ take fixed
parts as in Theorem~\ref{T:tracedual}. The fixed orbit
contributes its positive part and each exchanged pair
contributes both signs.
\end{proof}

\begin{cor}\label{C:cyclictrace}
If $G$ is cyclic, let $L_i$ have degree $3^i$ over $k$ and
$q_i=\rk A(L_i)/2$. Then on actual points, for $l<m$,
\[
  \operatorname{Tr}_{L_m/L_l} A(L_m)=\pi^d A(L_l),
  \qquad d=\sum_{i=l+1}^m
     \left(2-\frac{q_i-q_{i-1}}{3^{i-1}}\right).
\]
Once three ramifies in $L_l/k$ one has $d=m-l$.
In any infinite tower as above with unbounded decomposition
group at three, including the anticyclotomic $\Z_3$-extension,
the universal norms at each finite level are precisely torsion.
If the decomposition group at three is finite, the universal
norms at $M$ are the trace image from any finite normal layer
containing $Mk$ in which this group already has its full order.
\end{cor}
\begin{proof}
Only the first ramified step can change $W$ in a cyclic tower.
At that step the lower local rank is zero or one. In the latter
case $B$ consists of one point and $b_i=|S|-1$, giving the
stated exponent. At rank zero any power of $\pi$ acts invertibly
on the finite point group. All other steps follow from the
scalar formula and Theorem~\ref{C:localrank}. In an infinite tower $W$ eventually stabilizes. If $h$ tends to
infinity, apply the scalar formula and finite generation above
such a layer, using that all trace quotients are three-primary
and there is no three-torsion. Otherwise all further local
steps are trivial once the full decomposition group is reached,
and the scalar formula gives surjectivity.
\end{proof}

\section{The size of the three-primary group in radical fields}
\label{sec:statistics}

Return to Section~1 with $h\ge1$, $V=\F_3^h$, $z=3^h-1$. Fix finitely many curves
$E_i:y^2=x^3+d_i$ with $d_i\in\Q^\times$. In each discriminant
order $|\disc J|\le X$, $J=R_U$ or $R_Uk$, use uniform markings.
Put $L=\log\log X$, $K_W=R_W k$, $K=K_V$, $G_W=\Gal(K_W/k)$ and
\[
 H_i(M)=\log_3\#\X(E_i/M)[3^\infty],\qquad
 A_i(W)=\dim_{\F_3}\X(E_i/K_W)[3]^{G_W}.
\]
Let $S$ include $2,3$ and all coefficient primes. Write $v_p\in V^*$
for the valuation row at $p$. For each line $P\le V$ put
\[
 \begin{split}
 N_{d,P}&=\sum_{p\notin S,\ v_p(P)\ne0}\one_{\chi_d(p)=1},
 \qquad \chi_d(p)=\leg{d}{p},\\
 Y_i(p)&=\sum_{v\mid p\ {\rm in}\ k}\dim_{\F_3}\widetilde E_i(\F_v)[3],
 \qquad B_i(W)=\sum_{p\notin S,\ v_p|_W\ne0}Y_i(p).
 \end{split}
\]

\begin{thm}\label{T:gauss}
Jointly for all $i$ and $W\le V$,
\begin{align}
 H_i(R_W)&=2\sum_{P\le W}\max\{N_{d_i,P},N_{-3d_i,P}\}
                         +O_{\PP}(1),\label{eq:maxrule}\\
 H_i(K_W)&=2H_i(R_W)+O_{\PP}(1),\qquad
 A_i(W)=B_i(W)+O_{\PP}(1).\nonumber
\end{align}
The last estimate also gives the invariant $3$-Selmer dimension
and log order of the invariant three-primary group.
Each conjugation sign contributes half of $B_i(W)$ up to
$O_{\PP}(1)$, so $\dim_{\F_3}\X(E_i/R_W)[3]\ge B_i(W)/2-O_{\PP}(1)$.
For the maximum $\mathcal E$ of the absolute errors in the
equalities and the positive shortfall in the lower bound one has
\[
         \PP(\mathcal E>t)\ll e^{-ct}\qquad(1\le t\le\log L).
\]

If every $d_i,-3d_i$ is nonsquare, the range extends to
$t\le c_1 L/\log L$ for some $c_1>0$.

For the joint limit write $Z$ for the vector of summands of all
$N,B$, evaluated on an independent uniform nonzero row and uniform
Frobenius in the compositum of $k$, the quadratic fields of the
characters and the three-division fields. Then
\[
       \frac{(N,B)-zL\,\E Z}{\sqrt{zL}}
          \ \Longrightarrow\ \mathcal N(0,\E ZZ^{\mathsf T}).
\]
Center \eqref{eq:maxrule} by the same expression in the means.
In the limit take the larger Gaussian coordinate at a tie
and the coordinate of larger mean otherwise. The limit is independent
of the joint rank profile and fixed local data.
\end{thm}

\begin{thm}\label{T:signedblocks}
Write $C_j^\sigma$ for $\mathcal O/\pi^j$ with conjugation
$x\mapsto\sigma\bar x$, $\sigma=\pm1$. With probability
$1-O(L^{-c})$, simultaneously for every $i,W$, the invariant group
$\mathcal I_i(W)=\X(E_i/K_W)[3^\infty]^{G_W}$
and the following direct sum become isomorphic on removing a
summand of bounded order from each, respecting $\mathcal O$ and $c$.
Use one term for each $p\notin S$ with $v_p|_W\ne0$,
putting $\delta_p=\one_{\{-4d_i\in\F_p^{\times3}\}}$.
\[
 \begin{cases}
 C_2^{\chi_{d_i}(p)} & p\equiv2\bmod3,\\
 C_{1+\delta_p}^+\oplus C_{1+\delta_p}^-
     & p\equiv1\bmod3,\ \chi_{d_i}(p)=1,\\
 0 & \text{otherwise}.
 \end{cases}
\]
If all $d_i,-3d_i$ are nonsquares, the exceptional probability is
$\exp(-\Omega(L/\log L))$.
In particular the four multiplicities at lengths one and two
can be included in the joint Gaussian law, by appending their
local indicators to $Z$.
\end{thm}

For pure cubic fields $R$ and independent standard normals $Z_1,Z_2$
the respective marginal laws are
\[
 \frac{H_F(R)-4L}{\sqrt{8L}}\Rightarrow Z_1,\qquad
 \frac{H_{D_1}(R)-2L}{\sqrt L}\Rightarrow\sqrt3 Z_1+|Z_2|.
\]
In fact $H_{D_1}(R)-H_{D_{17}}(R)=O_{\PP}(1)$ as for any fixed
cubic twists of one another.

\begin{proof}[Proof of Theorems~\ref{T:gauss} and~\ref{T:signedblocks}]
\emph{Prime data.}
Fix valuation and unit maps to the local cube classes at $S$.
Off $S$ the squarefree support $u$ has cutoff
$T=(X/C)^{3/(2[J:\Q])}$ since tame inertia has order three.
Before unit and spanning tests use weight $z^{\omega(u)}$ and
independent uniform nonzero rows. Then $\log\log T=L+O(1)$.
Apply the interval decomposition of \cite[Section 3]{Tw}.
There are $o_{\PP}(\sqrt L)$ small primes and the remaining
Frobenius classes are independent with Chebotarev probabilities
up to $o(1)$ in total variation, by \cite{LO} in the fixed
extension. Include fixed cyclotomic fields for unit tests.
By the Selberg--Delange ratio for weights $z e^{t/\sqrt{zL}}$
and $z$, $(\omega(u)-zL)/\sqrt{zL}$ is asymptotically standard
normal. Conditional on the count the centered sum has covariance
limit $\operatorname{Cov} Z$ by the ordinary central limit theorem.
Count fluctuations add $(\E Z)(\E Z)^{\mathsf T}$.

Reserve $\lfloor L^{1/4}\rfloor$ large primes. Their rows span
with high probability and their contributions mix the unit
maps and the bits
\[
                b_P=\sum_{p\notin S,\ v_p(P)\ne0}[p\equiv2\bmod3]\pmod2 .
\]
Indeed the unit components are independent uniform multiples
of the row, independent of the inert bit by coprime orders and
the Chinese remainder theorem. Increments generate the product
by $TT^\top=I$ in Section~1 and include zero. Fourier inversion
gives uniformity independently of earlier slots, with $o(1)$
change to the normalized sums.

\emph{Rational factors.}
For $0\ne x\in P$ put $E_{i,x}:y^2=X^3+d_i a_x^2$.
Simultaneously outside a set of probability $O(L^{-c})$ these curves
have full BSD and rank given by the negative root sign, a fixed
local bit plus $b_P$ modulo two by \cite[Section 8]{Tw}.
Moreover
\[
 \log_3\#\X(E_{i,x}/\Q)[3^\infty]
       =(N_{-3d_i,P}-N_{d_i,P})_++O_{\PP}(1).
\]
Indeed the active and inactive supports $a,b$ have weights
$m=2\cdot3^{h-1}$ and $z-m$, with uniform active exponents.
Apply \cite[Theorem 3, Proposition 18 and Corollary 19]{Tw}
to $a\le T/b$, using the prime formula for the imbalance.
Dropping coprimality in the exceptional count costs at most a
bounded factor since
\[
 \sum_{b\le T}\frac{\mu^2(b)(z-m)^{\omega(b)}}b
                \ll (1+\log T)^{z-m}.
\]
For $T/b\ge\exp\sqrt{\log T}$ one has
$\log\log(T/b)\ge L/2-O(1)$. Thus the rank bound at $k=2$
and the exponential tail for the log order in \cite{Tw}
give $O(L^{-c})$ and $O(e^{-ct})$ respectively, reducing
the threshold by a fixed factor if needed. For two nontrivial
characters the same results give $\exp(-\Omega(L/\log L))$
and the longer tail range. The other range
is empty for $z=m$. Otherwise sum over $a\le\exp\sqrt{\log T}$
first and use the support bound for $b\le T/a$.
Its relative mass is
\[
 \ll(\log T)^{-m}\sum_{a\le\exp\sqrt{\log T}}
               \mu^2(a)m^{\omega(a)}/a\ll(\log T)^{-m/2}.
\]
The finitely many local tests cost bounded factors.
By \eqref{eq:weil} all ranks are bounded by a fixed constant
and given by the base ranks and these bits off the same
exceptional set. In the rest of the proof we work on this
bounded-rank event.

\emph{One local cancellation.}
Use the isogeny
$f:A=\prod_{x\in W} E_{i,x}\to B=\Res_{R_W/\Q}E_i$
of \eqref{eq:weil}, with $E_{i,0}=E_i$. Its adjoint composes
with it to $[|W|]$ by character orthogonality. For $c_v(f)$
the local cokernel size divided by the kernel size, the
Greenberg--Wiles formula \cite[Theorem 8.7.9]{NSW} and local
isogeny duality give
\[
 \prod_v c_v(f)=
   \frac{\#\Sel_f(A)}{\#\Sel_{\widehat f}(B^\vee)}
   \frac{\#B^\vee[\widehat f](\Q)}{\#A[f](\Q)}.
\]
The ratio of the two $\X$-kernels is $\#\X(A)/\#\X(B)$ by
perfect Cassels--Tate duality and \cite{Fin}. Point indices cost
$O(1)$ in logarithms by the rank bound and fixed degree.
Shapiro therefore gives
$H_i(R_W)=\log_3\#\X(A)[3^\infty]-\sum_v\log_3 c_v(f)+O(1)$.
The places in $S$ and infinity cost $O(1)$ by fixed local degree
and the bound on the exponent of kernel and cokernel.

At $p\notin S$ the ratio counts three-primary torsion in $B(\Q_p)$
divided by that in $A(\Q_p)$ since $p\ne3$. Put $W'=W\cap\ker v_p$.
The fields from $W'$ are unramified at $p$ and any remaining step
is totally ramified. Thus reduction gives exactly the same torsion
on the target for $W'$ and $W$. For $W'$ the ratio is one by good
reduction and isogeny over the residue field. Each remaining source
factor has inertia invariants on three-primary torsion equal to
the kernel of $1-\zeta_3$ by tame cubic twisting. Its rational
part has size three precisely when $\chi_{d_i}(p)=1$.
Thus $-\sum_{p\notin S}\log_3 c_p(f)=2\sum_{P\le W}N_{d_i,P}$.
Adding the rational terms proves \eqref{eq:maxrule}.
Quadratic descent to $R_W$ adds the $-3$ twist, which interchanges
the two counts, proving the normal-layer formula.

\emph{Invariants and their signs.}
Put $E=E_i$, $\mathcal I=\mathcal I_i(W)$.
At a good place $v\nmid3$ of $k$ the local restriction kernel
on $H^1(k_v,E)$ is dual to the norm quotient. Trace is onto
on formal points since the degree is a unit. On reduction the
unramified norm is onto by Lang's theorem and inertia multiplies
by its order. The quotient is therefore
$\widetilde E(\F_v)/3$ at ramified places and zero otherwise.
Let $\Delta$ be the sum of these local restriction kernels off $S$.

Pull all local kernels on $H^1(k_v,E)[3]$ back to
$H^1(k_v,E[3])$ and let $T$ be the resulting Selmer group over $k$.
Both maps
\[
                \Delta\ \longleftarrow\ T\
                         \longrightarrow\ \mathcal I[3]
\]
have kernel and cokernel of bounded dimension, equivariantly
for $\mathcal O$ and conjugation. On the left, the kernel is
bounded by the fixed base Selmer group and the terms at $S$.
The cokernel is bounded by the dual base Selmer group by the
localization argument of \eqref{eq:excess}. On the right,
restriction to $\Sel_3(E/K_W)^{G_W}$ has bounded errors by
inflation--restriction with coefficients $E[3](K_W)$.
Passing to $\mathcal I[3]$ costs bounded dimensions from
$E(K_W)/3$ and its first cohomology by the rank bound.
This also computes the invariant Selmer dimension.

Moreover $[\mathcal I:\mathcal I[3]]$ is bounded. Indeed the
obstruction to lifting an invariant torsor lies in
$H^2(G_W,E(K_W))$, of bounded order by the rank bound and fixed
degree. Three-primary lifts localize into $\Delta$ off $S$,
with bounded factors above $S$ by local duality and fixed
degree, and finite kernel over $k$. This gives
$\#\mathcal I\ll\#\Delta\ll\#\mathcal I[3]$.

Every finite $\mathcal O$-module with semilinear involution
is a sum of $C_j^\sigma$. Choose a signed basis modulo $\pi$
adapted to the images of the subgroups killed by $\pi^j$,
and lift in the same signs by averaging. These lifts generate
and the orders give a direct sum by the elementary divisors
over $\mathcal O$. Blocks of length above two in $\mathcal I$
have bounded total order by the index bound. On modules killed
by three the dimensions in both signs of the module and its
image under $\pi$ determine all four multiplicities, since
$\pi$ reverses signs. Each of these dimensions changes by
$O(1)$ in the two maps above.

It remains to read $\Delta$. Local duality uses adjoint
$-\pi$. At inert $p$, Frobenius has square $[-p]$ by the
trace-zero calculation in Corollary~\ref{T:dyadic}. Thus
$\widetilde E(\F_{p^2})/3$ identifies with $E[3]$ on reduction
by multiplication by $(p+1)/3$. Its $\pi$-kernel has sign
$\chi_{d_i}(p)$ from the points at $x=0$. The dual therefore
has this generator sign and length two. At split primes the
two places are exchanged. The division polynomial
$3x(x^3+4d_i)$ gives length zero for $\chi_{d_i}(p)=-1$
and $1+\delta_p$ otherwise, with opposite generator signs in
the two resulting summands. This proves Theorem~\ref{T:signedblocks}
and the sign estimates. Quadratic descent gives the bound
over $R_W$. The errors bounded on the rank event also satisfy
the stated tail, since in either range the exceptional
probability is $O(e^{-ct})$ for sufficiently small $c$.

\emph{Examples.}
For $h=1$ one count for $F$ is the full support count. For
$D_1,D_{17}$ the two tests are independent fair bits on primes.
The normal pair therefore has variances $1/2$ and covariance
$1/4$. Writing twice its maximum as the sum plus the absolute
difference gives the asserted limit. For $A_i(V)$ the covariance
matrix after division by $\sqrt{zL}$ for these two curves is
$\left(\begin{smallmatrix}4&34/9\\34/9&4\end{smallmatrix}\right)$
with mean coefficients $5/3$. Indeed $Y_i=2$ at inert primes
and at split primes it is $2\one_{\chi_{d_i}=1}
(1+\one_{-4d_i\ {\rm cube}})$ by the division polynomial.
The two cube tests are independent over $k(\sqrt{-1})$ by
valuations at two and seventeen. For $F$ the values two and
four are equiprobable, giving coefficients $3,10$.
\end{proof}

\subsection{Rank profiles and the local row at a companion prime}
Put $n=3^h$, $N=(n-1)/2$,
$B_h=(n-1)/3$, $C_h=(n-1)(n-3)3^{-7/3}$ and
$p_h=(B_h+C_h)/(1+2B_h+C_h)$.

\begin{thm}\label{T:mixture}
In either discriminant ordering of Theorem~\ref{T:gauss},
full BSD for $F$ holds on the entire subfield lattice of $K$
with density one. The limiting ranks have the following joint law.
With probability $1-p_h$ put $\ell=0$. Otherwise choose a uniform
nonzero $\ell\in V^*$. Independently mark every projective point
$P$ of $\ker\ell$ by a fair bit $Z_P$. For every $W\le V$ put
\[
  a_W=\#\{P\le W:\ell|_P\ne0\},\qquad
  \rk F(R_W)=a_W+2\sum_{P\le W\cap\ker\ell} Z_P .
\]
Adjoining $k$ doubles these ranks. This finite law is independent
in the limit of all the limits in Theorem~\ref{T:gauss}.
In particular, conditional on $a=a_V$, the top real rank is
$a+2\operatorname{Bin}(N-a,1/2)$, with $a=0$ or $n/3$.
For pure cubic fields the probabilities at ranks $0,1,2$ are
$5/14,2/7,5/14$.
\end{thm}
\begin{proof}
At three use the valuation and unit rows $\ell,j\in V^*$
with unit generator $2$. Put $t=\dim\langle\ell,j\rangle$.
The different exponents $d$ over $k_3$ follow from
Corollary~\ref{C:realdefect}, summing $4+3\cdot8=28$ in
the plane by conductor--discriminant. By total ramification
locally and the global permutation characters,
\[
 v_3(\disc K)=n(1+d/3^t),\qquad
 2v_3(\disc R_U)=v_3(\disc K)-1.
\]
Indeed twice the reflection permutation character equals the
regular character plus the trivial minus the quadratic one.
Apply Artin conductors. The tame exponent $2[J:\Q]/3$ now
gives relative weight $3^{-3d/(4\cdot3^t)}$ per pair in
both orders before removing markings.
\[
\begin{array}{lrrr}
\toprule
(\ell,j)&d&\text{number}&\text{weight per pair}\\ \midrule
(0,0)&0&1&1\\
\ell=0,\ j\ne0&4&n-1&1/3\\
\ell\ne0,\ j\in\langle\ell\rangle&8&3(n-1)&1/9\\
\ell,j\text{ independent}&28&(n-1)(n-3)&3^{-7/3}\\
\bottomrule
\end{array}
\]
This gives $p_h$ and uniformity of the nonzero row.

The signs on $P$ agree exactly for $\ell|_P=0$ by
\cite[Theorem 11]{Tw}. Apply the independent fair bits of
Theorem~\ref{T:gauss} and \eqref{eq:weil}, since $F$ itself
has rank zero and full BSD.
\end{proof}

\begin{cor}\label{C:randomcomp}
Fix finitely many pairs $E=D_b,E^\circ=D_{r_*^j b}$ with $b$
any positive rational cube class, $r$ any odd inert prime
outside its support, and $j=1,2$. Put
$q=\rk E(\Q)+\rk E^\circ(\Q)$ for each pair. In either order
above, with probability $1-o(1)$, for every pair and every
subfield $M$ of $K$ one has
\[
  \rk E(M)+\rk E^\circ(M)=[M:\Q]
       \quad\Longleftrightarrow\quad
       q=1\ \text{and } r\text{ is unramified in }M .
\]
Given ramification at $r$ in $R_W$, the excess over $|W|+q-1$
for that pair tends in law to a sum of $|W|/3$ independent fair signs.

Suppose all $q=1$, as for the pairs of Theorem~\ref{T:maximal}.
Then with probability $1-o(1)$ all these curves have full BSD
over every subfield of $K$ and the largest subfield giving
all equalities is $K_{W_*}$, $W_*=\bigcap_{r\in\mathcal R}\ker v_r$,
where $\mathcal R$ is the set of primes used. Its law satisfies
\[
 \lim\PP(W\subseteq W_*)=\prod_{r\in\mathcal R}
              \frac{r+3^{h-\dim W}-1}{r+3^h-1}.
\]
\end{cor}
\begin{proof}
Include $\mathcal R$ in $S$ in Theorem~\ref{T:gauss}.
For $a=ba_x$ the ranks of $D_a,D_{r_*^j a}$ have the same
parity exactly when $v_r(x)=j$. Indeed the difference of
the two isogeny Selmer dimensions gives rank parity by the
isogeny sequences and the square ratio of the two $\X$-kernels.
In the isogeny ratio the factor at two is constant by vanishing
of both local $H^1$ groups. The multiplier is a cube at three.
At every other prime the ratio depends only on whether the
valuation is zero modulo three, by good reduction or the two
inertia-fixed lines as in Proposition~\ref{P:descentpair}.
At $r$ switching between these two cases changes the ratio
by a factor $3^{\pm1}$. This proves the parity test, giving
odd $q$ at $x=0$.

By \eqref{eq:weil} and the rank bits of Theorem~\ref{T:gauss},
outside an exceptional set of probability $o(1)$ the excess
over $|W|$ for $R_W$ is therefore
\[
              q-1-\sum_{x\in W,\ v_r(x)=j} w(D_{ba_x}),
\]
where $w$ is the root number. The sum is empty for $v_r|_W=0$
and otherwise has odd size $|W|/3$ on distinct projective
lines, hence independent fair signs in the limit. Adjoining
$k$ doubles the excess. Since $Mk=K_W$ for some $W$ and $k$
is unramified at $r$, this proves the equivalence.
If $q=1$ the base curves also have full BSD by \cite{Low,Fin},
giving the full lattice assertion. Finally the support cutoff
weights each nonzero row at $r$ by $1/r$ relative to zero,
multiplicatively in $r$. Exactly $3^{h-\dim W}$ rows vanish
on $W$, proving the formula.
\end{proof}

\appendix
\section{The different and the norm at three}\label{app:localnorm}
\begin{proof}[Proof of Lemma~\ref{L:three}]
Put $\pi=\sqrt{-3}$, $u^2=\pi$, $B'=B(u)$ for intermediate
fields $B$, and let $F_0/F$ be the maximal unramified part.
The substitution $x=1+\pi X$, $y=u^3 Y$ gives good reduction
over $F'$ with model
$Y^2=X^3-\pi X^2-X,\ T=-X/Y$.
The special fibre has trace zero over $\F_3$, hence order prime
to three over every finite residue extension by the Frobenius
recurrence. Thus on passing to the formal subgroup at both ends,
the image of the norm modulo three is unchanged. The original
points correspond to anti-invariants for $u\mapsto-u$, so the
formal parameters are the anti-invariant elements of
$\mathfrak m_{B'}$.

Over $F$ the coordinate $t=T/u=-(x-1)/y$ identifies this
formal subgroup modulo three with $\mathcal O_F/3$ additively.
Indeed the addition law is odd, with cubic coefficients in
$\pi\mathcal O_F$ since the reduced automorphism
$(X,Y)\mapsto(-X,iY)$ multiplies $T$ by $i$ for $i^2=-1$.
Upon dividing the sum of $u t_i$ by $u$ all nonlinear
coefficients are divisible by $\pi^2$. The quotient has size
nine by the formal logarithm and $D_1(F)[3]=0$ (both constituents
have character $\chi_{-1}$). Thus it suffices to calculate the
norm modulo depth five in $T$. The unramified step $F_0/F$
is surjective by the trace on each graded piece and completeness.
One may project to the anti-invariants by the idempotent for
the tame involution. Henceforth $e>1$.

\emph{The terms of the formal sum.}
Let $I=\Gal(N'/F_0')$ of order $e$. Expand the $e$-fold
formal sum of the $\sigma T$ for $\sigma\in I$, and group
monomials by left translation of $I$ on the variables.
The coefficients lie in $\mathcal O_F$ and only odd total
degrees occur. An orbit with stabilizer $H$ contributes its
coefficient times the trace of its monomial from $(N')^H$
to $F_0'$. All depths are normalized in the field in question.

For $B=N^H$ with $a=[B:F_0]>1$ we have
\[
 d(B/F_0)\ge2(a-1),\qquad
 d(B'/F_0')=2d(B/F_0)+1-a\ge3(a-1).
\]
The first inequality follows by subtracting the different
formulas for $N/F_0$ and $N/B$: each element outside $H$
contributes at least two since inertia is wild. The second
uses the tame quadratic steps. In particular any element of
$\mathfrak m_{B'}$ has trace of depth at least two by the rule
\[
 \operatorname{Tr}_{B'/F_0'}\mathfrak m_{B'}^j
      =\mathfrak m_{F_0'}^{\lfloor(j+d(B'/F_0'))/a\rfloor},
\]
which follows by testing containment via the inverse different.

Every orbit with $1<|H|<e$ contributes zero modulo depth five.
If the coefficient is divisible by $\pi$, its trace term has
depth at least four, hence at least five by anti-invariance.
Otherwise the monomial is a cube in $B'$. Indeed, identify the
variables in each $H$-orbit and reduce modulo $\pi$. All
nonfixed monomials cancel in orbits, and a fixed monomial is
uniquely recovered from the resulting exponents by dividing
by $|H|$. The resulting series is the formal sum of
$[|H|](T_j)$, whose reductions are $\pm T_j^{|H|^2}$ since
the square of Frobenius is $[-3]$ on the special fibre.
Thus every original exponent is divisible by $|H|$ and the
cube root is still $H$-fixed. The trace of a cube is the cube
of the trace modulo three, giving depth at least four as well.

For $H=I$ the term is a power of $Z=\operatorname{N}_{N'/F_0'}T$
in the ordinary field norm. Its coefficient at power $j$ equals
the coefficient of $T^{ej}$ in $[e](T)$ modulo three, by
identifying all variables as before. Only $j=1,3$ need attention.
The invariant differential starts with
$(1-\pi T^2+\cdots)dT$, so $[3](T)=3T+8\pi T^3+\cdots$
by the formal logarithm. For $e\ge9$ the coefficient at
$T^e$ in $[e]$ is zero modulo three by composition, since
the first cubic coefficient is nilpotent modulo three.
The coefficient at $T^{3e}$ is zero modulo $\pi$ by the
Frobenius identity. For $e=3$ these two terms together give
\[
                          -\pi Z-Z^3
                           \pmod{\mathfrak m_{F_0'}^5}.
\]

\emph{The free orbits.}
These give ordinary traces from $N'$. The largest source depth
allowing a nonzero trace modulo depth four is
$j_*=4e-1-d(N'/F_0')=5e-2-2d$.
No trace term can have depth one. If $j_*<1$ they all vanish
modulo depth five by anti-invariance. If $j_*\ge1$, take $T$
at depth $j_*$. The only contributing free orbit is the linear
trace, which gives every residue at depth three by the trace
rule. Projecting to anti-invariant inputs preserves this
surjectivity, since the involution acts by $-1$ at depth three.
The unramified trace onto the final residue field is onto.
This proves the formula for $e\ge9$.

For $e=3$, the two nonidentity inertia elements contribute
equally to $d$, so $d$ is even. The different bound
$4\le d\le e-1+v_N(e)=8$ leaves three cases.
For $d=4$ use $j_*=5$ as above, where $Z$ has depth at least
five. For $d=8$ only $-\pi Z-Z^3$ remains. Writing $Z=u x$,
the residue of $x$ can be prescribed by multiplying a depth-one
anti-invariant input by units of $F_0$ (cubing is bijective
on the residue field). The output divided by $u\pi$ has residue
$-x-x^3$, whose residue trace runs over $\F_3$.

Finally suppose $d=6$, so $j_*=1$. Write
$N=F_0(\sqrt[3]{1+c\pi})$ with $c$ a unit. Indeed a Kummer
generator of nonzero valuation modulo three can be arranged
to have valuation one, giving different exponent eight by
the Eisenstein polynomial. For a unit generator normalize the
residue to one. The polynomial discriminant has valuation six,
so the cube root generates the full ring of integers. Its
difference $\lambda$ from one is therefore a uniformizer,
and $\lambda^3+3\lambda^2+3\lambda=c\pi$ gives $c$ a unit.
The Kummer line is fixed pointwise by $\Gal(F_0/F)$, a
three-group. Hence $\bar c\in\F_3^\times$, since a cube
congruent to one modulo $\pi$ is one modulo $\pi^2$.

Write $T=u(z/\lambda+w)$ with $z\in\mathcal O_{F_0}$ and
$w\in\mathcal O_N$. We have
$\operatorname{Tr}(1/\lambda)=3/(c\pi)$,
$\operatorname{N}\lambda=c\pi$ and
$\operatorname{Tr}_{N/F_0}\mathcal O_N\subseteq3\mathcal O_{F_0}$.
Thus $Z/u$ has residue $z^3/c$, and
$(\operatorname{Tr} T-\pi Z-Z^3)/(u\pi)$ has residue
$-(z+z^3+z^9)/c$. Its residue trace to $\F_3$ vanishes.
Thus the final unramified norm vanishes modulo three.
\end{proof}

\paragraph{Acknowledgements.}
The author used OpenAI's GPT-6.3 Astra for research and writing.


\begingroup\small
\begin{thebibliography}{99}
\setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}
\raggedright
\bibitem{BKNO} A. Burungale, S. Kobayashi, K. Nakamura and K. Ota.
\href{https://arxiv.org/abs/2608.06879}{Anticyclotomic Iwasawa theory of CM elliptic curves at ramified primes}.
arXiv:2608.06879.
\bibitem{BT} A. Burungale and Y. Tian.
\href{https://arxiv.org/abs/2506.03465}{A rank zero $p$-converse to a theorem of Gross--Zagier, Kolyvagin and Rubin}.
arXiv:2506.03465.
\bibitem{BF} A. Burungale and M. Flach.
\href{https://arxiv.org/abs/2206.09874}{The conjecture of Birch and Swinnerton-Dyer for certain elliptic curves with complex multiplication}.
arXiv:2206.09874.
\bibitem{NSW} J. Neukirch, A. Schmidt and K. Wingberg.
\emph{Cohomology of Number Fields}. Second edition, Springer, 2008.
\bibitem{LO} J. C. Lagarias and A. M. Odlyzko. Effective versions of the Chebotarev density theorem. In \emph{Algebraic Number Fields}, Academic Press, 1977, 409--464.
\bibitem{Tw} Y. Liu. \emph{Full BSD for cubic and quartic twists ordered by conductor}. Companion manuscript, 26 December 2026.
\bibitem{Tate} J. H. Silverman. \emph{Advanced Topics in the Arithmetic of Elliptic Curves}. Graduate Texts in Mathematics 151, Springer, 1994.
\bibitem{AD} J. S. Milne.
\href{https://www.jmilne.org/math/Books/ADTnot.pdf}{Arithmetic Duality Theorems}.
Second edition, 2006.
\bibitem{Des} J. Desjardins.
\href{https://doi.org/10.5802/jtnb.1112}{Root number of twists of an elliptic curve}.
J. Th\'eor. Nombres Bordeaux \textbf{32} (2020), 73--101.
\bibitem{KS} P. Koymans and A. Smith.
\href{https://arxiv.org/abs/2405.09311}{Sums of rational cubes and the $3$-Selmer group}.
arXiv:2405.09311.
\bibitem{Mi} J. S. Milne.
\href{https://jmilne.org/math/articles/1972a.html}{On the arithmetic of abelian varieties}.
Invent. Math. \textbf{17} (1972), 177--190.
\bibitem{Low} OpenAI.
\href{https://github.com/openai/math/tree/main/preprints/Exact-Birch-Swinnerton-Dyer-Formula-from-Low-Selmer-Corank-October-7-2026}{Exact Birch--Swinnerton-Dyer Formula from Low Selmer Corank}.
7 October 2026.
\bibitem{Fin} OpenAI.
\href{https://github.com/openai/math/blob/main/lean/docs/386.md}{The Birch and Swinnerton-Dyer rank conjecture and Tate--Shafarevich groups}.
19 December 2026.
\bibitem{ERH} OpenAI.
\href{https://github.com/openai/math/blob/main/lean/docs/384.md}{The extended Riemann hypothesis for Dedekind zeta functions}.
December 2026.
\bibitem{S} A. Smith.
\href{https://arxiv.org/abs/2503.17619}{The Birch and Swinnerton-Dyer conjecture implies Goldfeld's conjecture}.
arXiv:2503.17619.
\bibitem{WZ} H. Wu and L. Zhu.
\href{https://arxiv.org/abs/2611.29541}{Rank-two twists of the Fermat cubic with $3$-primary Tate--Shafarevich group $(\Z/3\Z)^{2m}$}.
arXiv:2611.29541.
\bibitem{Hex} F. Alderliefste.
\href{https://hexagonmath.org/2612.00633v2}{Prescribed pairs of three-primary Tate--Shafarevich groups on marked cubic twists, after Koymans--Smith, Wu--Zhu and Frei--Tinkov\'a}.
Hexagon 2612.00633v2, 7 December 2026.
\end{thebibliography}
\endgroup
\end{document}